\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=139mm,textheight=213mm,centering,headheight=16pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array,enumitem}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{hyperref}
\definecolor{ink}{RGB}{22,54,81}
\definecolor{ocean}{RGB}{0,96,86}
\definecolor{pale}{RGB}{229,244,241}
\hypersetup{pdftitle={Multilinear and entropy periods of a single rank-three matroid},pdfauthor={},pdfsubject={Matroid representations and computability},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=ocean,urlcolor=ocean}
\setlist{leftmargin=1.8em,itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathcal F}
\newcommand{\Lin}{\mathcal L}
\newcommand{\W}{\mathcal W}
\newcommand{\E}{\mathcal E}
\newcommand{\fr}{\operatorname{Fr}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\one}{\mathbf 1}
\newcommand{\unit}{\mathsf u}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ce}{computably enumerable}
\newcommand{\pos}{\ZZ_{>0}}
\newcommand{\primes}{\mathcal P}
\newcommand{\prim}{\overline{\FF}_p}
\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries\color{ink} Multilinear and entropy periods\\[4pt] of a single rank-three matroid\par}
\end{center}

\begin{abstract}
Fix a prime $p$. In which dimensions does a given matroid have a multilinear representation in characteristic $p$? For which $t$ is its rank function, multiplied by $t\log p$, the entropy function of finite random variables? We construct a single simple $3$-connected rank-three matroid for which both sets are eventually the multiples of the same prescribed $g(p)$, simultaneously at all primes. For fixed positive $m,k$ and $g(p)\mid mp^k$, the precise computability requirement is that the divisibility relation $g(p)\mid t$ be computably enumerable. The width assertion holds over every field of the given characteristic and also for the dual.

One can simultaneously prescribe any realizable Frobenius flock spectrum as the algebraic and flock spectra of both matroids, and any finite subset of it as the linear spectrum, subject to period one there. We use results of Yifeng Li for the flock statements. The entropy converse recovers an abelian group from incidence alone. Even the multiplicity of each cyclic primary factor of this group is constrained by the prescribed period. With finite flock spectrum we allow arbitrary computably enumerable support containing that spectrum and force every primary subgroup to be elementary abelian.
\end{abstract}


\medskip
\noindent\textbf{Reading guide.} Sections~\ref{sec:clock}--\ref{sec:systems} prove the dimension constraints. Readers concerned only with widths and entropy can use the shorter construction in Corollary~\ref{cor:standalone}. The additional geometric conclusions use Sections~\ref{sec:flock}, \ref{sec:pins} and \ref{sec:SL}.

\newpage
\tableofcontents

\section{The varying prime}\label{sec:intro}

Consider a matroid which has multilinear representations in every positive characteristic. Suppose the matroid is fixed once and for all. Can we tell, on being given a prime $p$, whether one of the possible widths in characteristic $p$ is prime to $p$? Can we tell whether one of them fails to be divisible by $p^2$?

Here is an example in which both questions encode arbitrary nested enumeration processes. Let $B\subseteq A$ be \ce\ sets of primes. There is one finite simple $3$-connected matroid of rank three with the following table.
\begin{center}
\begin{tabular}{lccc}
\toprule
 & $p\in B$ & $p\in A\setminus B$ & $p\notin A$\\
\midrule
Width period over $\FF_p$ & $1$ & $p$ & $p^2$\\
Width period over $\prim$ & $1$ & $p$ & $p^2$\\
Entropy exponent period & $1$ & $p$ & $p^2$\\
\bottomrule
\end{tabular}
\end{center}
The meaning of an entry $a$ is that all sufficiently large multiples of $a$ work and no nonmultiple works at any size. Thus the first question tests membership in $B$ and the second tests membership in $A$. Both may be undecidable. The same answers hold for the corresponding questions about entropy exponents. No linearity is required in the definition of that row.

In this example even the set of characteristics supporting an algebraic representation may be chosen to be empty, or to consist of all positive characteristics. Width one need never occur. In particular period one need not be witnessed by a scalar representation.

\subsection{Definitions}

All matroids in the constructions are finite. We write $r_M$ for the rank function, $E$ for the ground set, $M^*$ for the dual and $\primes$ for the primes. Our convention for a multilinear representation of a loopless matroid $M$ over a field $K$ in width $d\ge1$ is a collection of subspaces $U_e$ of one vector space satisfying
\begin{equation}\label{eq:width}
 \dim_K\sum_{e\in I}U_e=d\,r_M(I)\qquad(I\subseteq E).
\end{equation}
The set of such $d$ is $\W_K(M)$. In particular every $U_e$ has dimension $d$. We can take the ambient space to be the sum over $E$.

A family of finite random variables is an \emph{entropy representation at scale $\lambda$} if
\begin{equation}\label{eq:entropy}
 H(X_e:e\in I)=\lambda\,r_M(I)\qquad(I\subseteq E),
 \qquad\lambda>0.
\end{equation}
Here $H$ is Shannon entropy with natural logarithms. An \emph{entropy alphabet size} is an integer $q>1$ for which $\lambda=\log q$ works. This terminology asserts no condition on the supports in advance. We will prove uniformity on supports of cardinality $q$ for the matroids in question. For each integer $b>1$ write
\[
 \E_b(M)=\{t\in\pos:b^t\text{ is an entropy alphabet size of }M\}.
\]
The integer $b$ need not be prime.

A subset of $\pos$ has \emph{period $a$} in this paper if it is contained in $a\pos$ and omits only finitely many members of $a\pos$. We leave the period of the empty set undefined. All width and exponent sets above are additive. Direct sums of subspace arrangements add widths. Independent copies of entropy models paired element by element add scales. For additive sets the convention agrees with the least eventual period whenever the set is nonempty, as we recall in Section~\ref{sec:arithmetic}.

Write $\Lin(M)$ and $\A(M)$ for the sets of characteristics, allowing zero, in which $M$ is linearly or algebraically representable over some field. For the latter we require elements in an extension of a base field whose transcendence degrees over that field are exactly the prescribed ranks. Write $\F(M)$ for the Frobenius flock characteristic set, a set of primes. Section~\ref{sec:flock} recalls the precise definition.

\subsection{The main prescription}

Fix positive integers $m,k$. The condition on the period function $g\colon\primes\to\pos$ is
\begin{equation}\label{eq:prescription}
 g(p)\mid mp^k,\qquad
 \mathcal D_g=\{(p,t)\in\primes\times\pos:g(p)\mid t\}
 \quad\text{is \ce}.
\end{equation}
An enumeration need not give the last change of the current candidate for $g(p)$. It need not give $g(p)$ at all as the output of a terminating algorithm.

\begin{theorem}[Simultaneous prescription]\label{thm:main}
Let $S$ be the Frobenius flock characteristic set of any finite matroid. Let $L$ be a finite subset of $S$. Assume \eqref{eq:prescription} and $g(p)=1$ on $L$. There exists a finite simple $3$-connected rank-three matroid $M$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Lin(M)=\Lin(M^*)=L$, and
\[
 \A(M)=\A(M^*)=\F(M)=\F(M^*)=S.
\]
\item Neither matroid has a multilinear representation in characteristic zero. Over every field $K$ of characteristic $p>0$,
\[
 \W_K(M)=\W_K(M^*)\quad\text{has period }g(p).
\]
For each $p$ a common threshold works for all such fields.
\item Every scale of $M$ is $\log q$ for an integer $q>1$. For such an alphabet one necessarily has
\begin{equation}\label{eq:val}
  g(p)\mid v_p(q)\quad\text{for all primes }p.
\end{equation}
Conversely there are thresholds $c_p$ such that \eqref{eq:val} suffices whenever each positive $v_p(q)$ is at least $c_p$. In particular $\E_b(M)$ has period
\begin{equation}\label{eq:lcm}
  \lcm_{p\mid b}\frac{g(p)}{\gcd(g(p),v_p(b))}
\end{equation}
for every $b>1$.
\end{enumerate}
\end{theorem}

For example, take $m=1$, $k=2$ and $g$ from the initial table. For each prime begin by enumerating the multiples of $p^2$. Upon seeing $p$ enter $A$, include all multiples of $p$, and upon seeing it enter $B$, include every positive integer. Dovetailing these enumerations gives $\mathcal D_g$. Take $L=\varnothing$. The empty flock set and the set of all primes are both available, by the inconsistent and the empty system of field equations in the characterization recalled below.

The restriction to the divisor bound in \eqref{eq:prescription} is a restriction on the theorem. We do not assert that all matroid periods have such a bound. Within it, enumerability is necessary, as is the condition on $L$. The extra freedom of nonlinear entropy models makes the common period assertion stronger than an assertion about the prime fields alone.

\begin{theorem}[Finite flock spectrum and restricted support]\label{thm:support}
Let $L\subseteq S$ be finite sets of primes. Let $P$ be any \ce\ set of primes containing $S$. Require \eqref{eq:prescription} only on $P$, so $\mathcal D_g$ has first coordinate in $P$, and require $g=1$ on $L$. The conclusions of Theorem~\ref{thm:main} hold with the following changes.
\begin{enumerate}
\item The width sets in positive characteristic are empty off $P$ and have the prescribed periods on $P$.
\item Every prime factor of an entropy alphabet belongs to $P$. The valuation and sufficiency conditions apply on $P$. If some prime factor of $b$ lies outside $P$, then $\E_b(M)$ is empty.
\item In every entropy representation the abelian group recovered from the common line in Section~\ref{sec:group} has elementary abelian primary subgroups.
\end{enumerate}
\end{theorem}

We also prove a different simultaneous prescription. It has no obstruction in characteristic zero above width one.

\begin{theorem}[All higher widths]\label{thm:all}
For $L,S$ as in Theorem~\ref{thm:main}, there exists a finite simple $3$-connected matroid of rank three satisfying part \textup{(i)} there, with the following width properties for both $M$ and $M^*$.
\begin{enumerate}
\item Every $d\ge2$ occurs over every infinite field and every sufficiently large finite field. A common field-size bound works for all these widths.
\item Every sufficiently large $d$ occurs over every field, with a single width threshold independent of the field.
\end{enumerate}
\end{theorem}

\subsection{Scope of the inputs}

We use the preprint of Yifeng Li \cite{FlockLi} for the general description of $S$, the extraction of coefficients from a flock, and the implication from a solution by skew monomials to algebraic representations on both sides of duality. We state these inputs explicitly. The matrix and entropy arguments are independent of their proofs. For the period and entropy assertions alone one may take $S=L=\varnothing$, omit the flock construction, and obtain the same period table with no flock-theoretic input. We give this shorter route in Section~\ref{sec:assembly}. The characteristic equations are adapted from \cite{Ganz} and proved here in the form used.

\section{Context and method}\label{sec:context}

\subsection{Two uses of dimension}

Multilinear representations admit a description using skew partial fields \cite{PVZ}. For matroids arising from incidence constraints it is useful to keep the blocks visible. A single gate can then be tested against ordered matrix multiplication. This follows a line of work going back to coordinatization in projective geometry, including the group geometries of Dowling \cite{Dowling}, the constructions of Evans and Hrushovski \cite{EH}, and the von Staudt constructions of K\"uhne, Pendavingh and Yashfe \cite{KPY}. The dimension of the input and the dimension of the representation play different roles in related decision problems. K\"uhne and Yashfe \cite{KYarr} proved undecidability of representability by $c$-arrangements when the matroid is an input.

Yangcheng Li \cite{DimLi} realizes arbitrary additive dimension sets uniformly over infinite fields. That paper also proves that over a fixed infinite field no algorithm, given a matroid, can always compute the period even under additional restrictions on the first possible width. One cannot obtain the problem considered here just by fixing one of those additive sets. For a fixed nonempty additive subset of $\pos$, membership is decidable by a finite residue table. In our problem there is one matroid, and changing the characteristic changes the table.

Prescribing a set of characteristics with at least one width is a third problem. The classification in \cite{Ganz} permits arbitrary \ce\ support in positive characteristic when there is no representation in characteristic zero. We use a separate matrix system for each of finitely many dimension tests. Each such system turns on a full tail of dimensions at every accepted prime. A second set of equations imposes a precise divisor on that tail.

\subsection{Why entropy requires a converse}

The rank identities \eqref{eq:entropy} belong to the study of entropy polymatroids \cite{Fujishige}. A uniform linear map supplies an entropy model immediately from a subspace representation over a finite field. The reverse implication is problematic because exact entropy identities express functional dependence and independence without specifying any operations on the alphabets. The partition viewpoint of Mat\'u\v{s} \cite{Matus}, the representation of Dowling geometries by partitions \cite{MB}, and the almost affine codes of Simonis and Ashikhmin \cite{SA} are useful here. K\"uhne and Yashfe \cite{KYentropy} prove undecidability for entropic representability, again with varying input matroid. Related questions of implication and coding are treated by C.~T.~Li \cite{CTL}.

For our incidence pattern, a single product gate determines a group of simultaneous symmetries of one Latin square. Two additional product occurrences per label make both input roles available. Comparing them forces each label to act by an automorphism. An addition gate makes the group abelian. We then apply exact matrix equations to characteristic subquotients of that group. In fact the resulting constraints hold for the multiplicity of each cyclic summand size separately, even when the group has elements of order greater than $p$ in its $p$-primary part.

\subsection{Which characteristics agree}

For background on linear and algebraic characteristic sets see Brylawski \cite{Brylawski}, Kahn \cite{Kahn}, Gordon \cite{Gordon} and Cartwright and Varghese \cite{CV}. Bollen, Draisma and Pendavingh \cite{BDP} developed the passage from algebraic representations in characteristic $p$ to Frobenius flocks. Cartwright \cite{Cart} gave a construction of the underlying valuation. The one-dimensional group approach is developed further in \cite{BCD}.

A flock retains a weight as well as a field coefficient. To impose an ordinary additive relation on coefficients it is important that the three weights agree. Yifeng Li \cite{FlockLi} enforces weight zero using a chain of products of fixed length. At the level of separated matrices the simplest application would also impose restrictions on the matrices being encoded. We replace each desired constraint by a diagram using four targets, twelve summands and twenty-four factors. The product chains are applied only to the factors. A generic decomposition shows why the resulting diagram lifts even at width two and for every choice of the chain length.

\subsection{Organization of the construction}

There are two largely independent issues. First, a finite system is to have prescribed readings as a system of scalar equations, a system of difference equations and a system of matrix equations. Second, a matroid must recover these readings from its representations, without identifying unequal labels or losing control of the dimensions.

\begin{center}
\begin{tikzpicture}[font=\small,>=Latex,box/.style={draw=ink,rounded corners=2pt,fill=pale,align=center,inner sep=5pt,text width=54mm}]
\node[box] (a) at (0,0) {Finite-field automorphisms\\and scalar solutions};
\node[box] (b) at (6.9,0) {Matrix equations\\and dimensions};
\node[box,text width=76mm] (c) at (3.45,-1.8) {Ordered equations on separated labels};
\node[box,text width=76mm] (d) at (3.45,-3.2) {Weight constraints and both input roles};
\node[box,text width=76mm] (e) at (3.45,-4.6) {Rank-three point configuration};
\node[box] (f) at (0,-6.45) {Flock coefficients\\and algebraic representations};
\node[box] (g) at (6.9,-6.45) {Widths and\\finite entropy groups};
\foreach \u/\v in {a/c,b/c,c/d,d/e,e/f,e/g}
\draw[->,thick,ink] (\u)--(\v);
\end{tikzpicture}
\end{center}

The arrows in the diagram indicate the order of construction. For necessity we must argue in the opposite direction. In particular an arbitrary multilinear representation recovers equations with \emph{inner} operators which may be nontrivial. The existence argument needs only matrices with identity operators. That distinction dictates the triangular equations in Section~\ref{sec:triangular}.

\section{Reading the characteristic}\label{sec:clock}

We use finite lists of equations in a unital associative ring. A polynomial in these equations is a signed sum of ordered products with integer coefficients. In particular an equation involving an inverse always stands for a pair of polynomial equations with a new unknown. The following version of the characteristic construction in \cite[Sections 7--8]{Ganz} includes a conclusion for finite abelian groups. We give details because the conclusion uses the way the start space is forced, beyond the question of existence over a field.

\begin{proposition}[Characteristic equations]\label{prop:machine}
For each \ce\ set $H$ of primes there is a finite system $\mathcal C_H$ of integer polynomial equations in noncommuting variables such that the following hold.
\begin{enumerate}
\item A solution in $\Mat_d(K)$, $d>0$, requires $\operatorname{char}K\in H$.
\item For $p\in H$ there are solutions in $\Mat_d(\FF_p)$ for every sufficiently large $d$.
\item If $G$ is finite abelian and the system has a solution in $\End(G)$, each primary subgroup of $G$ is elementary abelian. Every prime dividing $|G|$ belongs to $H$.
\end{enumerate}
\end{proposition}

\subsection{The instructions}

Use a deterministic program on natural counters which accepts precisely the primes in $H$ when its input is prime, and otherwise keeps running on all other prime inputs. We may use finitely many counters and finite states. The elementary operations are an increment, a decrement after a positive test, a zero test and a change of state. At most one unit is added to any counter in one step.

For completeness, write a finite tape stack as an integer in a fixed base, with its top symbol the least significant digit. Choose nonzero digits for all tape symbols. A push multiplies by the base and adds a digit. To multiply, move units to a scratch counter, using a fixed number of increments for each unit, and then transfer back. To pop, move one unit to a scratch counter for each group of units of size equal to the base, tracking the remainder in the finite control. More explicitly, decrement the original counter until zero, resetting a finite residue counter each time it reaches the base and incrementing the scratch counter on each reset. The final residue is the popped symbol. Empty reads are handled separately. Two such stacks and the current scanned symbol simulate a tape. Initial input in a counter can be converted into a unary tape by a loop. Thus a program enumerating $H$ and waiting for its input to appear gives the required instructions. See also \cite{Dud,Soare} for counter machines and computability.

Introduce a start state with no incoming transition. Its instruction and that of a subsequent initialization state count the characteristic. At the scalar level use a parameter $u\ne0$, a clock $c$, an additive coordinate $a$, and coordinates $z_i$ for the counters. Initially
\[
 c=1,\qquad a=0,\qquad z_i=1\quad\text{for all }i .
\]
Each step preserves $u$ and replaces $c$ by $uc$. At every state other than the start, including the accepting state, require $c\ne1$. The first step and each repetition of the initialization instruction perform
\[
 a\longmapsto a+1,\qquad z_1\longmapsto u z_1 .
\]
The instruction tests $a+1$ before making the update and exits initialization exactly when this polynomial vanishes. Both branches have the same update. In positive characteristic $p$ this takes $p$ steps. In characteristic zero it runs forever.

Thereafter we use $z_i$ to represent $u^{h_i}$ for the value $h_i$ of the $i$th counter. Increments and decrements multiply this coordinate by $u$ and $u^{-1}$, respectively. The zero test uses $z_i-1$. The additive coordinate remains unchanged. We will justify the zero test from the clock, including on trajectories forced by matrices. At time $j$, counting also initialization, the intended counter values always satisfy
\begin{equation}\label{eq:unitbound}
 0\le h_i(j)\le j.
\end{equation}

\subsection{Idempotents and transitions}

For idempotents $J,P$ write $\iota(J,P,l)$ for the existence of new variables satisfying
\begin{equation}\label{eq:inject}
 \sum_{i=1}^l B_i P D_i=J.
\end{equation}
In endomorphisms of an abelian group this gives a split injection of $\im J$ into $(\im P)^l$ by $v\mapsto(PD_iv)_i$, with left inverse obtained by applying $J$ to the sum of the $B_i$ on the components. Over a field \eqref{eq:inject} holds precisely when $\rank J\le l\rank P$. Indeed any injection with the indicated domain and target admits a linear left inverse on the entire target. Compose the injection with $J$ and read both maps in components. No commutation with the other variables is imposed on $B_i,D_i$.

Take an idempotent $E$. All variables in the program apart from those of the external size comparison are supported on $E$, meaning $X=EXE$. In their equations the unit is $E$. The coordinates
\[
 U,\ C,\ A,\ Z_1,\ldots,Z_s
\]
commute pairwise, with $U,C,Z_i$ units in this corner. For each instruction branch $b$ introduce a projection $P_b$, that is, an idempotent with no self-adjointness condition. A terminal state has just one branch. Require
\[
 P_b P_{b'}=0\ (b\ne b'),\qquad \sum_b P_b=E,
 \qquad P_b Y=Y P_b
\]
for all coordinates $Y$. Put $P_v=\sum_{b\text{ at }v}P_b$ for each state $v$, and let $P$ be the start projection. Require
\[
 CP=P,\qquad Z_iP=P,\qquad AP=0 .
\]
A zero guard for a coordinate polynomial $f$ is implemented by $fP_b=0$. A nonzero guard means that $P_b f P_b$ has an inverse in the corner with unit $P_b$. We use this guard for $C-E$ at every nonstart branch and for the nonzero outcome of each test. An empty branch, on which $P_b=0$, presents no obstruction to these equations.

For each nonterminal branch $b$ with target state $v'$ add two pairs of maps $L_{bi},R_{bi}$, $i=1,2$. Write $f_{b,Y}$ for the specified update polynomial for the coordinate $Y$, using the inverse variable for $U^{-1}$. Require
\begin{align}
 L_{bi}&=P_{v'}L_{bi}P_b,\qquad R_{bi}=P_bR_{bi}P_{v'},\label{eq:trans1}\\
 R_{b1}L_{b1}+R_{b2}L_{b2}&=P_b,\label{eq:trans2}\\
 YL_{bi}&=L_{bi}f_{b,Y}.\label{eq:trans3}
\end{align}
The two outgoing maps are jointly injective on the branch. Their rank budget will allow the dimensions to decrease along a long accepting path. Finally impose
\begin{equation}\label{eq:budget}
 \iota(E,P,3),\qquad \iota(1,E,2).
\end{equation}
Only the second comparison uses the ambient unit and unrestricted variables. These equations describe a finite system since the set of instructions and the number of counters are fixed. They do not contain a variable specifying the running time.

\subsection{Necessity over a field}

Suppose a solution exists in positive dimension. Extend scalars to the algebraic closure. The start space is nonzero by \eqref{eq:budget}. On this space choose a common eigenvector for all the coordinates. Commuting endomorphisms over an algebraically closed field have a common eigenvector by taking a nonzero eigenspace of one and then restricting the others in succession. Let $u$ denote the eigenvalue of $U$, which is nonzero.

Suppose we have a common eigenvector in a state space with the intended coordinate values. Its projections onto the branches at that state are common eigenvectors with the same values whenever nonzero. A zero guard forces the scalar evaluation to vanish on any nonzero component. A nonzero guard forces the opposite. Thus the eigenvector belongs entirely to the prescribed branch. The statements also apply to polynomials involving the inverse coordinate, since the inverse acts on the vector by the reciprocal scalar.

Unless this is acceptance, at least one outgoing $L_{bi}$ takes this eigenvector to a nonzero vector by \eqref{eq:trans2}. The vector lies in the target state by \eqref{eq:trans1} and has exactly the updated eigenvalues by \eqref{eq:trans3}. In particular at each visited time $j>0$ we have $u^j\ne1$. All previous positive times have also been visited. Therefore \eqref{eq:unitbound} proves that at time $j$ the test $u^{h_i(j)}=1$ is equivalent to $h_i(j)=0$. This proves the induction without assuming unbounded multiplicative order in advance.

An infinite computation would produce infinitely many distinct eigenvalues of $C$, since any repetition would give $u^j=1$ at an earlier positive time. This is impossible in finite dimension. Hence the characteristic is positive and the computation accepts. This proves part 1 of Proposition~\ref{prop:machine}.

\subsection{Lifting acceptance to a tail of dimensions}

For $p\in H$ let $t$ be the number of steps through acceptance, counting the initialization. Take a finite extension of $\FF_p$ containing a unit $u$ of order greater than $t$. Such a field exists by cyclicity of the multiplicative groups of finite fields \cite{LN}. Give time $j$ a vector space of dimension
\[
 d_j=\left\lceil D/2^j\right\rceil\qquad(0\le j\le t)
\]
with $D\ge t+1$. Let the coordinates act by the scalar values of the intended computation there. The sum of these dimensions is at most $2D+t+1\le3D$. Each branch is the projection onto the sum of the time spaces visiting that branch. All guards hold.

For $j<t$ choose an injection into two copies of the next space. This is possible since $d_j\le2d_{j+1}$. For one fixed branch, the target time spaces for different visits are distinct. Thus the injections combine to a single injection into two copies of the target state. Choose a left inverse and take the two components of each map. This proves \eqref{eq:trans1}--\eqref{eq:trans3}. The dimension bound gives the first requirement of \eqref{eq:budget}.

Restriction of scalars gives an active solution of some size $D_0$ over $\FF_p$. It preserves sums and products of endomorphisms and the identity. For $h\ge1$ use $h$ copies of this solution as the image of $E$ and set all program variables to zero on a complement. The external comparison in \eqref{eq:budget} is possible for every ambient dimension $d$ in
\[
 hD_0\le d\le 2hD_0 .
\]
These intervals cover every integer from $D_0$ on. This proves part 2 of the proposition.

\subsection{The initialization over a primary group}\label{sec:elementary}

Over a finite abelian $p$-group an endomorphism need not admit the eigenvector argument just given. Nevertheless the first $p$ transitions alone impose a strong restriction.

\begin{lemma}\label{lem:elementary}
If $\mathcal C_H$ has a solution in the endomorphisms of a finite abelian $p$-group $D$, then $pD=0$.
\end{lemma}
\begin{proof}
Work in additive notation. Start with $\im P$, where $A$ acts by zero. At a visit to initialization after $j$ steps, consider a subgroup of that state on which $A$ acts by multiplication by $j$. The two branch projections preserve this condition on their images because they commute with $A$.

If $0\le j<p-1$, multiplication by $j+1$ is an automorphism of $D$. The component on the branch with zero guard $A+E$ must therefore vanish. The two maps in \eqref{eq:trans2} inject the subgroup jointly into two copies of the next state. On each image $A$ acts by $j+1$ by \eqref{eq:trans3}. This applies also at the first step with the start serving as the initialization state.

At $j=p-1$ the component on the branch with nonzero guard must vanish. Indeed $A+E$ acts as multiplication by $p$ on that component. Any element there is killed by a power of $A+E$, which is incompatible with invertibility unless the element is zero. On the branch with the zero guard, $p$ kills the component itself. Thus the group at this stage reached from the start is killed by $p$. Joint injectivity, applied backwards through the finite sequence of steps, shows $p\im P=0$.

By \eqref{eq:budget} the active group embeds in three copies of the start group. The ambient group embeds in two copies of the active one. Both embeddings are of abelian groups. Hence $pD=0$.
\end{proof}

Every endomorphism of a finite abelian group preserves each primary subgroup. Restrict a solution to each nonzero primary part and apply the lemma. The resulting group is an $\FF_p$-vector space and its additive endomorphisms are linear over $\FF_p$. Part 1 now forces $p\in H$. This proves part 3 of Proposition~\ref{prop:machine}.

\begin{remark}
A weaker existence proof could allow arbitrarily large padding without the first inequality in \eqref{eq:budget}. The last two embeddings in the proof of Lemma~\ref{lem:elementary} explain why this freedom would be unsuitable for the conclusion about elementary abelian groups.
\end{remark}

\section{Powers of the characteristic}\label{sec:triangular}

We next build one system with three interpretations. We use integer constants, ordered products, signed sums and unary symbols. These symbols act by automorphisms of a finite field in the \emph{difference} interpretation, and by the identity on an arbitrary field in the \emph{scalar} interpretation. In the \emph{endomorphism} interpretation they act by conjugation by invertible endomorphisms. Distinct conjugators are not required to commute. All symbols preserve the unit. We keep the written order of multiplication even in equations intended for field solutions.

\subsection{Choosing among finitely many systems}

Suppose $\mathcal C_b$ are systems on disjoint variable sets, indexed by a finite list of alternatives $b$. Introduce idempotents $e_b$ with
\[
 e_b e_{b'}=0\ (b\ne b'),\qquad \sum_b e_b=1 .
\]
Require every unary symbol to fix all $e_b$. Replace the unit in $\mathcal C_b$ by $e_b$ and support each variable of that system on $e_b$. In a field exactly one idempotent is one. The scalar or difference interpretation is therefore a disjunction. The variables of an inactive system can all be zero, including the variables representing inverses. This convention matters when some equations have nonzero integer constant terms.

In an endomorphism ring this construction splits the underlying object as a direct sum. Each conjugator preserves all summands, since it commutes with the projections. Thus the required equations hold in each nonzero summand with the corresponding unit. Conversely individual solutions on summands can be combined by direct sum, extending any unused conjugators by identities. This argument works on vector spaces and on finite abelian groups alike.

\subsection{A triangular system of shifts}

A repeated translation in characteristic $p$ has order $p$. We will need dimension divisibility by $p^k$ while allowing a solution in a finite field with automorphisms, whose automorphism group is cyclic. Requiring $k$ translations which each fix \emph{all} other coordinates would cause a problem in that group. We impose only the earlier-coordinate constraints.

\begin{lemma}\label{lem:triangular}
Take commuting coordinates $x_1,\ldots,x_k$ with $k\ge1$ and fresh unary symbols $\sigma_i$. Impose
\begin{align}
 \sigma_i(x_i)&=x_i+1 &&(1\le i\le k),\label{eq:tshift}\\
 \sigma_i(x_j)&=x_j &&(1\le j<i\le k).\label{eq:tfix}
\end{align}
\begin{enumerate}
\item Over every finite field these equations have a difference solution after finite extension. Any finite amount of previously specified finite-field data and its automorphisms can be retained.
\item No scalar solution exists. A matrix solution of positive dimension requires characteristic $p>0$ and dimension divisible by $p^k$.
\end{enumerate}
\end{lemma}
\begin{proof}
In an algebraic closure of the initial finite field, work in order of increasing $i$. Choose a power $Q_i>1$ of the characteristic such that $Q_i$th powering fixes all earlier field data. Take any root of $X^{Q_i}-X-1$. Use it for $x_i$ and use $Q_i$th powering for $\sigma_i$. All the finitely many chosen elements lie in a single finite extension. Any earlier field automorphism extends there by retaining its power of Frobenius. There is no requirement that the earlier operators fix the new roots.

With identity operators \eqref{eq:tshift} is impossible in a field. With inner automorphisms, taking the trace in \eqref{eq:tshift} excludes positive dimension in characteristic zero.

For positive characteristic extend scalars to the algebraic closure. At level $i$ take the simultaneous generalized eigenspaces for the prefix $x_1,\ldots,x_i$. These form a direct sum by successive primary decomposition, since every remaining coordinate preserves the summands already obtained. At level zero take just the full space. Each level refines the preceding one.

Let $T_i$ implement $\sigma_i$. It preserves every summand at level $i-1$ by \eqref{eq:tfix}. Within such a summand it takes the generalized eigenspace for the new eigenvalue $a$ bijectively onto the one for $a-1$, since
\[
 (x_i-(a-1)I)T_i=T_i(x_i-aI).
\]
Cycles have length $p$ with constant dimension along each cycle. At level $k$ there is no restriction to check. If every piece at level $i$ has dimension divisible by $p^{k-i}$, the cycle argument shows that each piece at level $i-1$ has dimension divisible by $p^{k-i+1}$. Induction gives the result at level zero.
\end{proof}

\begin{center}
\begin{tikzpicture}[font=\small,>=Latex]
\node[draw=ink,rounded corners,fill=pale] (r) at (0,0) {$V$};
\foreach \i/\x/\a in {1/-4/a,2/0/{a-1},3/4/{a-2}}{
 \node[draw=ink,rounded corners] (v\i) at (\x,-1.3) {$V_{\a}$};
 \draw[ink] (r) -- (v\i);
 \foreach \j/\y in {1/-1,2/0,3/1}{
  \node[circle,fill=ocean,inner sep=2pt] (e\i\j) at (\x+\y,-2.7) {};
  \draw[ink] (v\i)--(e\i\j);
 }
 \draw[->,ocean] (e\i1)--(e\i2);
 \draw[->,ocean] (e\i2)--(e\i3);
}
\draw[->,ocean] (v1)--node[above]{$T_1$}(v2);
\draw[->,ocean] (v2)--node[above]{$T_1$}(v3);
\node[align=center,text width=115mm] at (0,-3.55) {Within each parent, $T_2$ permutes pieces in triples.};
\end{tikzpicture}

\begin{minipage}{.9\linewidth}\small
\textbf{Figure 1.} One cycle at each refinement for $p=3$ and $k=2$. There may be more cycles within a parent. The first conjugator need not permute the pieces at the bottom.
\end{minipage}
\end{center}

\subsection{The factor prime to the characteristic}

Suppose $p\nmid m$. Add commuting $z,w$ with $w$ invertible, a fresh symbol $\sigma_0$, and the equations
\begin{equation}\label{eq:cyclo}
 \Phi_m(z)=0,\qquad \sigma_0(z)=z,\qquad \sigma_0(w)=zw .
\end{equation}
Here $\Phi_m$ is the $m$th cyclotomic polynomial. We may impose commutation of $z,w$ with every $x_i$ as well. In a finite extension take $z$ primitive of order $m$, then choose $Q>1$ a power of $p$ fixing $z$ under exponentiation. Take a root of $w^{Q-1}=z$ and use $Q$th powering for $\sigma_0$. This choice can be made before the choices in Lemma~\ref{lem:triangular}.

In a matrix solution each eigenvalue of $z$ has exact order $m$. Indeed $X^m-1$ has distinct roots in this characteristic and is the product of the cyclotomic factors indexed by divisors of $m$. On joint generalized eigenspaces of $(z,w)$ the transformation by the conjugator permutes pairs of eigenvalues as
\[
 (c,d)\longmapsto(c,c^{-1}d).
\]
To verify this, write each coordinate on the given space as its eigenvalue plus a nilpotent. The nilpotents commute and generate a nilpotent ideal in the coordinate algebra there. The expression $z^{-1}w$ therefore has generalized eigenvalue $c^{-1}d$. The inverse transformation has the opposite action. Since $d\ne0$, every orbit has length $m$. This proves divisibility by $m$ independently of the triangular argument. The dimensions are consequently divisible by $mp^k$.

\begin{remark}
For $m=1$ take $\Phi_1(X)=X-1$. The coordinate $z$ is allowed to equal the unit even though the labels in the later matroid construction must be distinct. Coordinates and labels have different meanings.
\end{remark}

\subsection{Exceptional primes}

For an individual prime $p$ impose $p\cdot1=0$ and take an integer lift $f_p$ of a monic irreducible polynomial of degree $mp^k$ over $\FF_p$. Such polynomials exist in every positive degree \cite{LN}. Use the system
\begin{equation}\label{eq:exception}
 f_p(x)=0,\qquad \sigma(x)=x^p .
\end{equation}
A root and ordinary Frobenius give the difference interpretation in a finite extension. Identity operators would force the root to lie in $\FF_p$, impossible because $mp^k>1$. For matrices the irreducible polynomial is separable and annihilates $x$, so the eigenspaces over the algebraic closure decompose the entire space. Frobenius acts transitively on the roots. Conjugacy of $x$ to $x^p$ makes the multiplicities equal on this orbit. The dimension is divisible by $mp^k$, also when $p\mid m$. Notice that this particular alternative kills its entire additive group by $p$ in any endomorphism solution.

\subsection{Translations for the matrix alternatives}

For fixed $a\ge1$ and $j\ge0$ use ordinary matrix units $E_{uv}$, $1\le u,v\le a$, satisfying
\[
 E_{uv}E_{rs}=\delta_{vr}E_{us},\qquad \sum_u E_{uu}=1.
\]
Independently of the unary symbols, use commuting variables $D_1,\ldots,D_j$ and invertible variables $T_1,\ldots,T_j$ with
\begin{equation}\label{eq:transl}
 T_i D_l T_i^{-1}= D_l+\delta_{il}1.
\end{equation}
Require all these variables to commute with all the matrix units. There are no translation equations when $j=0$.

\begin{lemma}\label{lem:multiple}
In characteristic $p>0$ these equations have a matrix solution of dimension $d>0$ if and only if $ap^j\mid d$. The sufficiency holds over the prime field.
\end{lemma}
\begin{proof}
The diagonal matrix units decompose the space into $a$ isomorphic summands. The translations preserve each. On the first summand Lemma~\ref{lem:triangular} applies to $j$ variables, using conjugation by $T_i$, if $j>0$. Thus the dimension is divisible by $ap^j$ even if $p\mid a$.

Use the usual units on $\FF_p^a$. On a second factor with basis $e_v$ indexed by $v\in\FF_p^j$, take $D_l e_v=v_l e_v$ and $T_i e_v=e_{v-\epsilon_i}$, with $\epsilon_i$ the $i$th coordinate vector. These formulas have the sign prescribed by \eqref{eq:transl}. Extend by identities on the other factor, and repeat by direct sum.
\end{proof}

\section{One system with several interpretations}\label{sec:systems}

We call the variables of a system its coordinates even though some will stand for projections or transition maps. The necessary field data will be a finite system $\mathcal S$ of integer difference polynomial equations. Its spectrum is the set of primes at which it has a solution in some finite field with some automorphisms. For now we assume this spectrum is $S$. The passage from a given flock spectrum to such a system uses \cite[Theorem 1.1]{FlockLi} in Section~\ref{sec:flock}. Products in $\mathcal S$ can be ordered arbitrarily before we start. Retain that order in all subsequent evaluations.

\subsection{The field alternatives}

Let $N=\prod_{p\in L}p$, with empty product one. For Theorem~\ref{thm:main}, use the following field alternatives in the disjunction construction of Section~\ref{sec:triangular}.
\begin{enumerate}
\item Impose $N\cdot1=0$ with no other equations in this alternative.
\item Require $mN$ invertible. Impose $\mathcal S$ with its own operators, the triangular system \eqref{eq:tshift}--\eqref{eq:tfix}, and \eqref{eq:cyclo}.
\item For each prime $p\mid m$ outside $L$, take a separate alternative with $p\cdot1=0$, the system $\mathcal S$, and \eqref{eq:exception} with a fresh operator.
\end{enumerate}
These alternatives already have scalar spectrum $L$ and difference spectrum $S$. Indeed in the second and third cases the solution of $\mathcal S$ can be extended to the new coordinates by the finite extensions just constructed. Conversely that solution is required there. In the first case use $L\subseteq S$. Over any field with identity operators the second and third cases are impossible.

For Theorem~\ref{thm:support}, retain only the first case and one copy of the exceptional-prime alternative for each $p\in S\setminus L$. Omit $\mathcal S$ entirely. All primes in a nonzero field alternative then belong to $S$. The spectra in the previous paragraph are unchanged for these data. More strongly, in an abelian group solution each such corner has squarefree exponent, since $N$ is squarefree and the exceptional case requires $p\cdot1=0$.

\subsection{The matrix alternatives}

Use $P=\primes$ for Theorem~\ref{thm:main} and the specified $P$ for Theorem~\ref{thm:support}. For every divisor $a$ of $m$ and $0\le j\le k$ let
\[
 H_{a,j}=\{p\in P:g(p)\mid ap^j\}.
\]
These sets are \ce\ by the hypothesis on the table. To enumerate one, inspect each pair $(p,t)$ in the enumeration and retain $p$ if $t=ap^j$. In particular we need no program for computing the exact period.

For the alternative indexed by $(a,j)$ impose, on mutually disjoint coordinates,
\begin{enumerate}
\item $\mathcal C_{H_{a,j}}$ from Proposition~\ref{prop:machine},
\item the matrix units and translations of Lemma~\ref{lem:multiple},
\item the equation
\begin{equation}\label{eq:commutator}
 (XY-YX)Z=1 .
\end{equation}
\end{enumerate}
There is no requirement that variables in different items commute. In particular the matrix units need not preserve program states. Equation \eqref{eq:commutator} excludes every field solution of this alternative. It admits matrices over every infinite field in every dimension at least two. To see this, take $X$ diagonal with distinct entries and $Y$ the permutation of one full cycle. The commutator is a weighted permutation matrix with every weight nonzero. Use its inverse for $Z$.

Write $\mathcal R$ for the disjunction of the field and matrix alternatives, using only the version appropriate to the theorem in question.

\begin{proposition}\label{prop:R}
The system $\mathcal R$ has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item It has a solution over a field with identity operators precisely in characteristics in $L$. In each of these characteristics a solution over the prime field exists. Its finite-field difference spectrum is $S$.
\item A matrix solution in positive dimension, with arbitrary inner operators, requires positive characteristic $p\in P$ and dimension divisible by $g(p)$.
\item For each $p\in P$ and every sufficiently large multiple $d$ of $g(p)$, every infinite field of characteristic $p$ admits a matrix solution in dimension $d$ with identity operators.
\item In the finite-spectrum version of Theorem~\ref{thm:support}, every solution in the endomorphisms of a finite abelian group forces elementary abelian primary parts, with primes in $P$.
\end{enumerate}
\end{proposition}
\begin{proof}
Part (a) follows from the field alternatives and \eqref{eq:commutator}. In the first field alternative of a matrix solution, $g(p)=1$. The other field alternatives in positive dimension force dimension divisible by $mp^k$, and all exclude characteristic zero. In the finite-spectrum version they also require $p\in S$. Each matrix alternative in positive dimension requires characteristic $p\in H_{a,j}$ and dimension divisible by $ap^j$ by Proposition~\ref{prop:machine} and Lemma~\ref{lem:multiple}. Adding corner dimensions proves (b).

For (c), every divisor $g(p)$ of $mp^k$ is of the form $ap^j$ with $a\mid m$ and $0\le j\le k$. For instance take $j$ to be the excess of $v_p(g(p))$ over $v_p(m)$ if positive and zero otherwise. Then $p\in H_{a,j}$ and we can use this one matrix alternative on the whole space. The program works in every sufficiently large size over the prime field, the matrix units and translations work in every multiple of $g(p)$, and \eqref{eq:commutator} works in every size at least two over the infinite field. All unused operators may act identically.

For (d), idempotents split the group additively, and the field alternatives have the asserted exponent property. Apply part 3 of Proposition~\ref{prop:machine} on each nonzero matrix alternative. The assertion survives taking the direct sum.
\end{proof}

\subsection{A separate system for all widths}

For Theorem~\ref{thm:all} use the same $\mathcal S$ and $N$. Introduce fresh coordinates $X,Y,Z,x_0$ and a fresh operator $\sigma_0$. Put $Q=1-(XY-YX)Z$ as a term. Require
\begin{equation}\label{eq:all}
 Q(\sigma_0(x_0)-x_0-N)=0,\qquad
 Q(N f)=0 \quad(f=0\text{ in }\mathcal S).
\end{equation}

\begin{lemma}\label{lem:allR}
The field conclusions of Proposition~\ref{prop:R}(a) hold for \eqref{eq:all}. There are matrix solutions with identity operators in every size $d\ge2$ over every infinite field.
\end{lemma}
\begin{proof}
On a field $Q=1$. With identity operators the first equation says $N=0$, and then we may use zero for every coordinate. With arbitrary automorphisms and $N\ne0$, the equations require $\mathcal S$. Conversely a difference solution extends to one of \eqref{eq:all} by adjoining a root of $X^p-X-N$ and taking Frobenius for the fresh operator. The old operators extend as before. For the matrix assertion solve \eqref{eq:commutator} and take every remaining coordinate zero. The term $Q$ vanishes.
\end{proof}

\section{The incidence construction}\label{sec:gates}

\subsection{Points and lines}

We use the gate geometry of Yifeng Li \cite[Table 1 and Lemma 6.1]{FlockLi}. We spell it out both for the width converse and because the incidence proof for nonlinear entropy models uses the private points.

A gate system has a finite set of labels including a unit label $\unit$. Each gate is either an addition $x+y=z$ or a product $xy=z$. For a product the factor order matters. In either case the output $z$ is different from both inputs. Neither input of a product is $\unit$. Equal inputs are permitted. We call a system satisfying these combinatorial requirements admissible.

Put all labels, together with two distinct new points $U,V$, on a common line. Each addition gets four new private points $0,1,2,3$. Each product gets five, numbered $0,1,2,3,4$. Numbers refer only to the indicated gate. For each column of the appropriate table put the indicated private points and the indicated common point on one line.
\begin{center}
\begin{tabular}{lcccccc}
\toprule
Addition & $01$ & $02$ & $12$ & $03$ & $13$ & $23$\\
Direction & $x$ & $z$ & $V$ & $V$ & $U$ & $y$\\
\midrule
Product & $012$ & $034$ & $13$ & $23$ & $14$ & $24$\\
Direction & $U$ & $V$ & $\unit$ & $x$ & $y$ & $z$\\
\bottomrule
\end{tabular}
\end{center}
We call the common point on such a line its direction. These tables and the common line specify all dependent triples of distinct points. Every pair is independent.

\begin{lemma}\label{lem:geom}
If the gate system is admissible and has at least one addition, these rules define a simple $3$-connected matroid of rank three.
\end{lemma}
\begin{proof}
Two designated lines have at most one point in common. Within a gate every private pair occurs in exactly one column. Two different columns through a fixed private point have distinct directions by the conditions on labels. Different gates have disjoint private points.

Take the independent sets to be the sets of size at most two and the triples contained in no designated line. For the only nontrivial augmentation, an independent pair $I$ must be enlarged using an independent triple $J$. If the pair lies on a designated line, at least one element of $J$ is outside that line. If there is no such line, any element of $J\setminus I$ works. A private point and $U,V$ form a basis.

In a simple rank-three matroid every rank-two set is contained in a line, possibly a two-point line. Two lines cannot cover the present configuration. One would have to be the common line, which has at least three points. The other would have to contain all four private points of an addition, which do not lie on one line. A coloop would permit a two-line cover, and a $2$-separation with both sides of size at least two would likewise require both ranks to be two. There are no loops or parallel elements. The connectivity criterion for matroids \cite[Chapter 8]{Oxley} now gives the claim.
\end{proof}

\subsection{Separated matrix assignments}

For a positive integer $d$ a separated matrix assignment over $K$ sends each label $s$ to a matrix also written $s$ in $\Mat_d(K)$. It satisfies all gate equations, sends $\unit$ to $I$, and obeys
\begin{equation}\label{eq:sep}
 s\in\GL_d(K),\qquad s-s'\in\GL_d(K)\quad(s\ne s').
\end{equation}
For $d=1$ we call this a separated scalar assignment. Separation is needed even between labels used in unrelated gates.

\begin{proposition}[Width transfer]\label{prop:transfer}
Let $M$ be the matroid of Lemma~\ref{lem:geom}. A width-$d$ representation over any field $K$ gives a separated matrix assignment in size $d$. Conversely such an assignment gives a width-$d$ representation over $K$ if $K$ is infinite.
\end{proposition}
\begin{proof}
For the first assertion work with row spaces. On the sum of the spaces of $U,V$ use two coordinate blocks with those spaces as axes. Every other common point is represented by the row space of $(I,s)$ since it is complementary to the second axis. Complementarity to the first axis forces $s$ invertible. A common choice of coordinates makes the unit matrix $I$. Disjointness of any two other point spaces gives \eqref{eq:sep} by subtracting one block row from the other.

In a single gate take point 0 as a third axis. This is possible because $U,V,0$ form a basis. Every private point has row frame $(A_i,B_i,I)$, since it too completes $U,V$ to a basis. Write $R_i=(A_i,B_i)$, so $R_0=(0,0)$. If $ij$ has direction $s$, the stacked rows for $i,j$ have rank $2d$. Their span meets the common two-block space exactly in the row space of $R_i-R_j$, which has dimension $d$. This space is the one assigned to $s$, by the rank of the collinear triple. The same rule holds with either axis as direction.

For a product we have $R_1=(P,0)$ and $R_3=(0,Q)$ for invertible $P,Q$. Direction $\unit$ on $13$ gives $Q=-P$. Multiply the first and second block columns on the right by $P^{-1}$ to normalize $R_1$ to $(I,0)$ and $R_3$ to $(0,-I)$. This conjugates every label by $P$, so an equation proved in these coordinates will hold in the original coordinates as well. From $012$ and $034$ and then $23$ and $14$ we get
\[
 R_2=(x^{-1},0),\qquad R_4=(0,-y).
\]
Consequently $R_2-R_4=(x^{-1},y)$ has direction $z$ precisely when $z=xy$. This verifies the order of the factors.

For an addition take $R_1=P(I,x)$, with $P$ invertible. The same normalization gives $R_1=(I,x)$ with conjugated labels. Directions $02,12$ force $R_2=(I,z)$, and $03,13$ force $R_3=(0,x)$. The direction of $23$ gives $z-x=y$. The normalization was private to each gate. Because all conclusions are simultaneous conjugation identities they hold for the one initial assignment of the common points.

For the converse, begin with two block columns and one further block column per gate. At the common points use the two axes and $(I,s)$, extended by zeros. For each private point put $I$ in the column belonging to its gate and zeros in all other private columns. For the first two blocks use the following arrays, in the order of the private indices.
\begin{align*}
 +\ & (0,0),\ (I,x),\ (I,z),\ (0,x),\\
 \times\ & (0,0),\ (I,0),\ (x^{-1},0),\ (0,-I),\ (0,-y).
\end{align*}
Each difference on a listed line is an invertible left multiple of the displayed direction frame. The cases within $012$ and $034$ use invertibility of $x-I$ and $y-I$. For $24$ the identity is $(x^{-1},y)=x^{-1}(I,xy)$. In the addition table, $z-x=y$ is invertible.

Two different direction frames stack to full rank $2d$ by \eqref{eq:sep}. Thus three private frames in one gate have total rank $3d$ unless, after subtracting one from the others, the resulting directions coincide. In that case the total rank is $2d$ and the three points lie on the same designated line. Two private points and a common point are tested by the same subtraction. A private point occurring alone from its gate in a triple contributes $d$ pivots in its own block column. The common line itself has the prescribed ranks. This verifies all ranks through triples.

Project the ambient space linearly to dimension $3d$. For each of the finitely many spans just checked one may preserve its dimension by requiring a suitable minor of the projection on that span to be nonzero. Such a minor exists as a nonzero polynomial, since that particular span has dimension at most $3d$ and admits an injective map to the target which extends to the ambient space. The product of the selected minors is nonzero, and an infinite field supplies a specialization. A larger set containing a basis now spans $3d$ dimensions. Otherwise it is contained in a line and its span is generated by any pair in it. This proves \eqref{eq:width}.
\end{proof}

\begin{remark}
The use of an infinite field is confined here to the simultaneous projection. In the converse from an arbitrary representation to matrices there is no change of field and no change of dimension. Both features will matter when a divisibility condition is transferred to widths over small finite fields.
\end{remark}

\section{Flock coefficients and a tropical addition law}\label{sec:flock}

\subsection{Definitions and the external implications}

For $a\in\ZZ^E$ let $V_a$ be an $r$-dimensional subspace of $K^E$. Write $\pi_D$ for coordinate restriction to $D\subseteq E$ and $Z_i$ for the endomorphism replacing coordinate $i$ by zero. A compatible family satisfies
\[
 V_a\cap\ker\pi_{\{i\}}=Z_i(V_{a+\epsilon_i})
\]
for every $a$ and $i$, where $\epsilon_i$ is the coordinate vector. A Frobenius flock over an algebraically closed field of characteristic $p>0$ additionally satisfies
\[
 w\in V_{a+\one}\quad\Longleftrightarrow\quad
 (w_i^p)_{i\in E}\in V_a .
\]
Here $\one$ denotes the all-ones vector. We use the convention of \cite[Definition 2.1]{FlockLi}. The support matroid has bases exactly those $D$ for which $\pi_D|_{V_a}$ is bijective for at least one $a$. We put $p\in\F(M)$ if $M$ is obtained in this way.

We use the following facts, with their hypotheses as indicated.
\begin{enumerate}
\item By \cite[Theorem 1.1]{FlockLi}, a set $S$ is the flock characteristic set of a finite matroid if and only if it is the spectrum of a finite system $\mathcal S$ of integer difference polynomial equations over finite fields. The number of unary symbols is finite and the automorphisms are existentially chosen.
\item Algebraic representability in characteristic $p>0$ implies $p\in\F(M)$, and $\F(M^*)=\F(M)$. See \cite{BDP,CV} and \cite[Proposition 2.4 and Lemma 4.4]{FlockLi}.
\item We use the gate coefficient extraction and the algebraic realization by monomials, stated precisely below. Both refer to the finite gate system in Section~\ref{sec:gates}.
\end{enumerate}
We never infer algebraicity of a dual by a general duality theorem for algebraic matroids. Our two lower inclusions use the same monomial construction.

\subsection{The coefficient input}

For an admissible finite gate system with private points, membership $p\in\F(M)$ gives a finite field $k$ of characteristic $p$, an automorphism $\sigma$ of $k$, weights $w(s)\in\ZZ$ and coefficients $c(s)\in k^\times$ for all labels. The conclusions we use from \cite[Proposition 6.4]{FlockLi} are
\begin{align}
 w(\unit)&=0,\qquad c(\unit)=1,\label{eq:fu}\\
 w(z)&=w(x)+w(y),\qquad
 c(z)=c(x)\sigma^{w(x)}(c(y)) \quad(xy=z),\label{eq:fp}\\
 c(z)&=c(x)+c(y)\quad(x+y=z,\ w(x)=w(y)=w(z)).\label{eq:fa}
\end{align}
The coefficients need not be distinct. Negative powers of $\sigma$ make sense because this map is an automorphism.

We need a further property of the particular weights in that proof. To specify the choice, first use the finite-field compatible family in the proof of part (b) of that proposition and apply part (a) to it. By \cite[Proposition 2.6]{FlockLi} there is a valuation $\nu$ on the bases, extended by $+\infty$ to the nonbases. In the minimizing convention, for bases $B,C$ and $i\in B\setminus C$ some $j\in C\setminus B$ satisfies
\begin{equation}\label{eq:exchange}
 \nu(B-i+j)+\nu(C-j+i)\le\nu(B)+\nu(C).
\end{equation}
The weight formula used in the proof of part (a) is
\begin{equation}\label{eq:w}
 d_s=\nu(isU)-\nu(isV),\qquad w(s)=d_{\unit}-d_s ,
\end{equation}
where $i$ is any private point, and concatenation denotes a set. We use the valuation of that compatible family together with its coefficients, rather than an arbitrary solution of \eqref{eq:fu}--\eqref{eq:fa}.

\subsection{An extra condition at every addition}

\begin{lemma}[Line identity]\label{lem:line}
For distinct collinear points $a,b,c$ in the rank-three configuration, $\nu(abt)-\nu(act)$ is independent of the point $t$ outside their line.
\end{lemma}
\begin{proof}
Compare $abt$ and $act'$ with $t,t'$ distinct outside the line. Exchanging $b$ for $t'$ would produce the nonbasis $abc$ in the other set. Thus \eqref{eq:exchange} forces the exchange of $b$ for $c$. Interchanging $t$ and $t'$ gives the reverse inequality and proves equality. This is the line identity used in \cite[Lemma 6.2]{FlockLi}.
\end{proof}

By this identity applied to $s,U,V$, the difference $d_s$ of \eqref{eq:w} is independent of $i$. If private points $i,j$ have direction $s$ which is a label, apply the same identity to $i,j,s$ with outside points $U,V$ to obtain
\begin{equation}\label{eq:dir}
 d_s=\nu(ijU)-\nu(ijV).
\end{equation}
In particular, adding or subtracting a point weight from all bases containing a given private point does not change the relevant $d_s$.

\begin{lemma}[Tropical sum]\label{lem:tropical}
At every addition $x+y=z$, the maximum of $w(x),w(y),w(z)$ occurs at least twice.
\end{lemma}
\begin{proof}
Subtract private point weights so that $\nu(iUV)=0$ for all private points. The exchange inequality is unchanged since it uses the same points with multiplicities on both sides. Write
\[
 H_{ij}=\nu(ijU),\qquad J_{ij}=\nu(ijV).
\]
The line $03V$ gives $J_{02}=J_{32}$ by Lemma~\ref{lem:line}, comparing the completions by $2$ and by $U$. The line $12V$ similarly gives $J_{01}=J_{02}$. The line $13U$ gives $H_{03}=H_{01}$.

With the common point $U$ and the other four points $0,2,3,V$, the minimum of the three values
\[
 H_{02}+\nu(3UV),\quad H_{23}+\nu(0UV),\quad
 H_{03}+\nu(2UV)
\]
occurs at least twice. Indeed, if one pair of bases gave a strictly smaller sum than both alternatives, exchanging a noncommon element by \eqref{eq:exchange} would contradict strict minimality. Each displayed second term is zero. Replacing $H_{03}$ by $H_{01}$ and subtracting the common $J$ value gives $d_z,d_y,d_x$ by \eqref{eq:dir}. Equation \eqref{eq:w} reverses the order and proves the assertion.
\end{proof}

If two summands have weights at most zero, so does their sum. If $r,r'$ are product inverses and both weights are at most zero, both vanish. These two elementary consequences will let us impose equality of weights without applying a power equation to the matrix value of a general label.

\subsection{Positive-characteristic lower inclusions}

Over $\prim$ use the skew polynomials with $\Phi c=c^p\Phi$. A monomial assignment sends labels injectively to $c\Phi^n$, $c\ne0$, $n\ge0$, sends $\unit$ to $1$, and respects all products in their given order. An addition uses three monomials of the same degree with the ordinary additive coefficient equation. Explicitly,
\[
 (a\Phi^i)(b\Phi^j)=a b^{p^i}\Phi^{i+j}.
\]
Under these hypotheses on an admissible finite system, \cite[Proposition 7.2(c)]{FlockLi} gives $p\in\A(M)\cap\A(M^*)$. The proposition uses the Ore division ring of additive polynomials and its dual construction. We only invoke it on assignments with nonnegative exponents, even though the converse \eqref{eq:fp} allows arbitrary integer weights.

For characteristic zero we use the following elementary implication instead. If finitely many coordinates in an extension give an algebraic representation, restrict to the finitely generated field they generate over the base. Their differentials in its module of K\"ahler differentials represent the matroid linearly. In fact a transcendence basis has independent differentials since derivations in the basis coordinates extend uniquely over a finite separable extension. Any algebraic element over the subfield generated by a subfamily has differential in the span of the differentials of that subfamily, by differentiating its separable minimal equation. Every independent subfamily extends to a transcendence basis and every dependent one contains such an algebraic dependence. These are standard characteristic-zero differential criteria \cite{Matsumura}. Consequently failure of linear representability excludes algebraic representability in characteristic zero.

\section{Encoding ordered equations}\label{sec:arithmeticgates}

The equations in Section~\ref{sec:systems} involve arbitrary integer constants, coordinates which may vanish, and unary symbols which need not act trivially. A label, on the other hand, must be invertible and distinct from all other labels. We give a version of the split construction of \cite[Lemmas 8.1--8.3]{FlockLi}, retaining the written order in every product. Related matrix separation arguments appear in \cite[Sections 4--5]{Ganz}.

\subsection{Terms and their two triples}

Take all the terms and subterms in a given finite system, identifying syntactically identical terms. Include the zero term. For every term $t$ take two disjoint triples of fresh labels
\[
 (\alpha_{t,1},\alpha_{t,2},\alpha_{t,3}),\qquad
 (\beta_{t,1},\beta_{t,2},\beta_{t,3}).
\]
Require the two sums to be equal by a signed linear relation. Write $[t]$ for their common sum, as a formal abbreviation only. It is never required to be a label value. The following additional signed relations describe the equations.
\begin{enumerate}
\item For an integer constant $a$ require $[a]=a\unit$ by a signed sum of copies of the unit. For $a=0$ use just the three summands of $[a]$.
\item For a sum or difference impose the corresponding signed equality between the three expanded sums. Original equations are treated by subtracting the two term sums.
\item For $t=vw$ add the nine product gates
\[
 \alpha_{v,i}\beta_{w,j}=D_{v,i,w,j}\qquad(1\le i,j\le3)
\]
and require $[t]=\sum_{i,j}D_{v,i,w,j}$. Use the same output for the same ordered pair of labels. Even when $v=w$, the triples are disjoint.
\item For each unary symbol $\sigma_l$ take one shared fresh label $J_l$. For each first-triple entry $a$ of a term to which $\sigma_l$ is applied introduce fresh labels $b,b'$ and three new product outputs
\begin{equation}\label{eq:opgate}
 J_l a=D,\qquad bJ_l=E,\qquad b'J_l=F,
 \qquad E+F=D .
\end{equation}
Use this test only once per pair $(l,a)$. For the image term require $[\sigma_l(t)]$ to equal the sum of the three pairs $b+b'$ for the first triple of $t$.
\end{enumerate}
The labels $J_l$ and the three outputs of each test in \eqref{eq:opgate} will be called operator labels. All other labels at this stage, including the unit, are called ordinary labels. These names refer to the syntax and do not require an ordinary label to be central in a ring.

\subsection{Signed relations with separated intermediates}

For each relation
\begin{equation}\label{eq:signed}
 \sum_{i=0}^{h-1}\epsilon_i \lambda_i=0,\qquad
 \epsilon_i\in\{1,-1\},\quad h\ge1,
\end{equation}
use new ordinary labels $I_i,H_i,P_i,T_i$ for $0\le i<h$. Use $I_h=T_0$ and $T_h=I_0$ as conventions, without new labels. Introduce
\begin{equation}\label{eq:polygon}
 H_i=I_i+\epsilon_i\lambda_i,\quad
 I_{i+1}=H_i+P_i,\quad T_i=T_{i+1}+P_i .
\end{equation}
For a minus sign write the first equation as $H_i+\lambda_i=I_i$. Include also the relation $\unit-\unit=0$ with its own fresh labels. Thus there is an addition even for a trivial original system.

Adding the differences of $I_i+T_i$ gives \eqref{eq:signed} in any additive abelian group. Conversely, given that relation, take $I_0,P_0,\ldots,P_{h-1}$ freely, compute the $H_i,I_{i+1}$ forward and the $T_i$ backwards starting at $T_h=I_0$. The computed value of $I_h$ agrees with $T_0$ precisely by \eqref{eq:signed}.

In these recurrences every output differs syntactically from its inputs, and $\unit$ never appears as an input of a product. This remains true for repeated summands in the original relation. In particular the construction is admissible even for a system without a field solution.

\begin{lemma}[Recovery]\label{lem:recover}
In any unital ring, a gate assignment satisfying these equations with $\unit=1$ and invertible $J_l$ recovers a solution of the original equations, the operator $\sigma_l$ acting by conjugation by $J_l$. In a flock coefficient assignment satisfying \eqref{eq:fu}--\eqref{eq:fa}, if every ordinary label has weight zero, the ordinary coefficients recover a field solution with $\sigma_l$ acting as $\sigma^{w(J_l)}$.
\end{lemma}
\begin{proof}
First apply the signed relations. In a unital ring the nine product outputs sum to $[v][w]$ by distributivity in that order. The operator equation gives $J_laJ_l^{-1}=b+b'$ and is shared consistently over its arguments. Thus term induction gives the prescribed equations. Separation plays no role in this direction.

For the coefficient assertion all ordinary additions now give the needed equalities. The three product outputs of a single operator test have weight $w(J_l)$. Its addition therefore applies at equal weight and gives
\[
 c(J_l)\sigma^{w(J_l)}(c(a))
     =c(b)c(J_l)+c(b')c(J_l).
\]
Cancellation of $c(J_l)\ne0$ gives the field version. Ordinary products have weight-zero factors and hence use untwisted multiplication.
\end{proof}

\subsection{Lifting matrices with identity operators}

\begin{lemma}\label{lem:matrixsplit}
A size-$d$ matrix solution over an infinite field $K$ with all operators acting identically lifts to a separated assignment on the gates so far. This includes $d=1$.
\end{lemma}
\begin{proof}
Use fresh independent scalar parameters for every triple. For the prescribed matrix sum $R$ take
\begin{equation}\label{eq:triple}
 aI,\qquad bI,\qquad R-(a+b)I .
\end{equation}
Throughout this proof a nonzero polynomial condition means that the polynomial is required to avoid zero. A finite set of such conditions with nonzero product can be realized simultaneously over $K$.

The top homogeneous parts in the parameters of \eqref{eq:triple} are scalar linear forms times $I$. Within each class of triples the forms are nonzero and pairwise nonproportional. Between classes they use disjoint variables. The top parts of the nine-product labels are products of one form from each class. No two distinct ordered pairs give the same product, by unique factorization and the separation of the parameter sets. It follows that every entry label and every product output so far is invertible generically, and the same holds for differences between them and from the unit. In detail, if the highest homogeneous matrix part of a polynomial matrix is $f I$, $f\ne0$, its determinant has highest part $f^d$.

For each argument entry $a$ in an operator test set $b=\zeta I$, $b'=a-\zeta I$, now writing $a$ for the argument matrix. Give each test its own parameter $\zeta$. These labels and their differences from earlier choices are separated generically. Within the pair their difference is $2\zeta I-a$, which is invertible in characteristic two because $a$ is. This realizes the identity-operator image.

For \eqref{eq:polygon} use fresh scalar multiples of the identity for $I_0$ and the $P_i$. Among the new labels other than the $P_i$ each contains the $I_0$ parameter. In addition $I_i,H_i$ contain the prefix $P_0,\ldots,P_{i-1}$ and $T_i$ contains the suffix $P_i,\ldots,P_{h-1}$. A proper prefix cannot equal a nonempty suffix as a set of indices. Equal prefixes occur only for $I_i,H_i$, whose difference is a signed invertible label. The different parameter supports give invertible differences generically. This checks also the two closing conventions.

Finally let $J_l$ be an independent scalar multiple of $I$ for each $l$. The new labels for this operator are that multiple times the unit and the argument and split entries in the tests. Those entries are distinct for the given operator and separated by the preceding choices. The multiple can be chosen to avoid all old singular differences because the leading matrix for each choice is invertible. Equation \eqref{eq:opgate} holds since these conjugations are identities.
\end{proof}

\subsection{Lifting finite-field automorphisms}

\begin{lemma}\label{lem:monosplit}
A difference solution over a finite field of characteristic $p$ lifts to an injective monomial assignment over $\prim$ with all ordinary labels of degree zero.
\end{lemma}
\begin{proof}
Represent each automorphism on the given field by a distinct positive power $\fr^{e_l}$ of Frobenius. This is possible by adding multiples of the degree over $\FF_p$. Use these same exponents on the algebraic closure.

Take the triples \eqref{eq:triple} over $\prim$ with $d=1$. For an operator test use $b=\zeta$ and $b'=a^{p^{e_l}}-\zeta$ with a fresh scalar parameter. Nonzero and distinct ordinary labels are obtained as in Lemma~\ref{lem:matrixsplit}, since the only within-pair issue in characteristic two involves $a^{p^{e_l}}\ne0$. For each fixed operator also require its split entries to be different from $1$ and from all the images $a^{p^{e_l}}$ in its tests. The images themselves are distinct and avoid $1$ by injectivity of Frobenius. Each additional exclusion for the split entries removes only finitely many choices for the new parameter. The signed relations hold for the intended sums by additivity of Frobenius, and their private ordinary labels can be chosen as before.

Put $J_l=\Phi^{e_l}$. Its three outputs in \eqref{eq:opgate} are $a^{p^{e_l}}\Phi^{e_l},b\Phi^{e_l},b'\Phi^{e_l}$. These are pairwise distinct across the tests of that operator by the choices just made. Distinct operators use distinct degrees and ordinary labels have degree zero. The product and addition rules now hold in the skew ring.
\end{proof}

\section{Forcing ordinary weights to vanish}\label{sec:pins}

Mark every ordinary label except the unit. This is done at the end of Section~\ref{sec:arithmeticgates}, before introducing any labels in this section. In particular the collection of marks is finite and will not grow while it is being processed.

\subsection{The power construction}

For a nonunit label $r$ and a positive integer $h$ introduce new labels
\[
 t,\ v,\ A_0,\ldots,A_h,\ B_0,\ldots,B_h,\ Z .
\]
Use the products
\begin{equation}\label{eq:power}
 \begin{gathered}
 tr=v,\qquad A_i v=A_{i+1},\qquad B_i t=B_{i+1}\quad(0\le i<h),\\
 A_h B_0=Z=B_h A_0 .
 \end{gathered}
\end{equation}
The chain is due to \cite[Lemma 9.1]{FlockLi}. Equating the weights of the last two products gives $hw(v)=hw(t)$, so \eqref{eq:fp} forces $w(r)=0$.

\begin{lemma}[Three lifts of a product chain]\label{lem:chain}
The construction \eqref{eq:power} extends each of the following assignments, always preserving separation or monomial injectivity as appropriate.
\begin{enumerate}
\item A separated scalar assignment over an infinite field with $r^h=1$.
\item A monomial assignment over $\prim$ with $r$ of degree zero, for arbitrary $h$.
\item A separated size-$d$ matrix assignment over an infinite field, with $r$ diagonalizable over the field and of determinant one, for arbitrary $h$.
\end{enumerate}
\end{lemma}
\begin{proof}
For scalars use $t,A_0,B_0$ as independent parameters. The final equality holds by $r^h=1$. The exponent vectors of the new values in these parameters are
\[
 (1,0,0),\quad(1,0,0),\quad(i,1,0),\quad(i,0,1),\quad(h,1,1).
\]
Only $t,v$ have the same vector, and $r\ne1$. Thus all values can be chosen distinct and nonzero and different from the finitely many old ones.

For monomials choose $t$ of degree zero with $v=tr$, both new degree-zero values avoiding the old ones. Require that neither $t$ nor $tr$ have multiplicative order at most $h$, excluding only finitely many further values. Take distinct positive integers $i,j$ larger than every old degree, and use
\[
 A_0=\Phi^i,\qquad B_0=b\Phi^j.
\]
The last product equality becomes
\[
 (tr)^{h p^i} b^{p^i}= b\, t^{h p^j}.
\]
It has a nonzero solution for $b$ by algebraic closedness. The $A$ and $B$ sequences have degrees $i$ and $j$, respectively. Within each sequence the order condition ensures distinct coefficients. The final product has the new degree $i+j$. This proves the monomial assertion without requiring any fixed order bound on $r$.

For matrices take an eigenbasis of $r$ and a cyclic permutation matrix $P$ for the basis vectors. There is a nonsingular diagonal matrix $T$ in this basis with
\[
 Tr=PTP^{-1}.
\]
Indeed the successive ratios of the diagonal entries are prescribed by the eigenvalues of $r$ and their product is one. Return $P,T$ to the original basis. Set
\[
 t=\alpha T,\qquad v=tr,\qquad
 A_0=\beta I,\qquad B_0=\gamma P.
\]
Then $vP=Pt$, hence $v^hP=Pt^h$, giving the last equality. Every new value is a monomial in $\alpha,\beta,\gamma$ times an invertible constant matrix. For two different exponent vectors the determinant of the difference is a nonzero polynomial. Indeed a monomial order gives an extreme term with coefficient a nonzero determinant. The same argument separates each new value from every old one. For $t,v$ use $v-t=t(r-I)$. The required choices therefore exist over the given infinite field.
\end{proof}

\subsection{Replacing a direct chain at a mark}

For each mark $r$ use fresh labels and products
\begin{equation}\label{eq:four}
 rJ=K,\qquad JJ'=\unit,\qquad KK'=\unit .
\end{equation}
Here $J$ is local to the mark and is unrelated to the earlier $J_l$. For each of the four targets $M=J,K,J',K'$ introduce private additions and products
\begin{equation}\label{eq:three}
 A+B=D,\qquad D+C=M,\qquad
 A=A_1A_2,\quad B=B_1B_2,\quad C=C_1C_2 .
\end{equation}
Use \eqref{eq:power} on each of the six factors of the three summands, with separate fresh chain labels and the same $h$ for all chains.

\begin{lemma}\label{lem:zero}
Every flock of the enlarged configuration gives weight zero to all marks in the extraction of Section~\ref{sec:flock}.
\end{lemma}
\begin{proof}
The six factors in \eqref{eq:three} have weight zero by the chains. Then $A,B,C$ have weight zero. Lemma~\ref{lem:tropical} gives $w(D)\le0$ and $w(M)\le0$. This holds for all four targets. The inverse pairs in \eqref{eq:four} have weight sums zero, so all four weights vanish. The first equation in \eqref{eq:four} gives $w(r)=0$.
\end{proof}

\begin{lemma}\label{lem:scalarfour}
In the scalar case over an infinite field, and in the monomial case over $\prim$ with a degree-zero mark, an assignment extends through \eqref{eq:four} and \eqref{eq:three} before attaching the product chains. The new values here have degree zero in the monomial case.
\end{lemma}
\begin{proof}
Choose $J$ freely and take $K=rJ$ and the indicated inverses. The four Laurent monomials are generically distinct since $r\ne1$ and nonzero. They avoid all old degree-zero values. For each target take fresh free scalars $A,B$ and put $D=A+B$, $C=M-D$. These are generically nonzero and distinct from each other and all earlier values. In characteristic two use $D-C=-M\ne0$. Split each nonzero summand $X$ as $R(X/R)$ using a new free nonzero parameter $R$. The two factors differ except at the roots of $R^2=X$. The remaining exclusions are finite as well.
\end{proof}

The finite set $L$ now enters in a specific way. For each $p\in L$ take a separated scalar assignment over $\prim$ from a scalar solution, by Lemma~\ref{lem:matrixsplit}. Extend through all marks by Lemma~\ref{lem:scalarfour}. Every chosen factor is of finite multiplicative order. Select $h>0$ divisible by all these orders at all these primes, with $h=1$ allowed when $L=\varnothing$. Then Lemma~\ref{lem:chain} gives all scalar lifts. The monomial lifts for the possibly infinite set $S$ work for this same $h$ with no further choices of chain lengths.

The second and third clauses of Lemma~\ref{lem:chain} impose different conditions. The remaining issue is that the matrices used in Section~\ref{sec:arithmeticgates} need not have determinant one or split eigenvalues. We next prove that the four-target construction removes both restrictions.

\section{Separated determinant-one decompositions}\label{sec:SL}

Throughout this section $K$ is an infinite field and $d\ge2$. We work first with independent indeterminates. Saying that a matrix is generic in an affine space means that its coordinates have the function field of that space over the current ground field. For an irreducible variety it means the corresponding statement on a dense open set. All choices to be specialized will be rational functions of a finite list of indeterminates. Each determinant, distinctness or pivot requirement will be a nonvanishing condition. Once the conditions hold in the rational function field, clearing denominators and specializing their finite product gives the choices over $K$ itself.

\subsection{Generic sums}

\begin{lemma}\label{lem:SLavoid}
For every fixed matrix $Z$, possibly singular, $\det(X-Z)$ is not identically zero on $\SL_d$. This holds over any extension of the ground field.
\end{lemma}
\begin{proof}
Take invertible $P,Q$ putting $PZQ$ in diagonal form. The matrices $PXQ$ as $X$ ranges over $\SL_d$ range over all matrices of determinant $\det(PQ)$. In this last space take a diagonal matrix whose entries are nonzero with that product and each avoid the corresponding entry of $PZQ$. These conditions hold on a nonempty open subset of a torus of dimension $d-1$, since every individual diagonal entry varies for $d\ge2$. We may make this test over an algebraic closure.
\end{proof}

We use that the special linear variety is geometrically irreducible and rational. For example $\GL_d$ is an irreducible open set in matrix space. Its product decomposition into $\SL_d$ and the nonzero scalars by scaling the first row shows irreducibility of $\SL_d$. Solving the determinant equation for one entry on a nonzero cofactor chart gives rational coordinates.

\begin{lemma}\label{lem:sum}
The map $(A,B)\mapsto D=A+B$ from $\SL_d^2$ to matrix space is dominant. It has rational coordinates on a dense open set of the source consisting of the entries of $D$ and additional independent affine parameters.
\end{lemma}
\begin{proof}
Take $D$ as a matrix of indeterminates. Choose the top $d-1$ rows of $A$ freely and use $B=D-A$. Denote by $a,b$ the respective last-row cofactor vectors of $A,B$. These depend only on their top rows. The equations for the last row $x$ of $A$ are
\begin{equation}\label{eq:rows}
 a\cdot x=1,\qquad b\cdot x=b\cdot D_{d,*}-1 .
\end{equation}
The minor on the first two positions is generically nonzero. Indeed the top rows of the two matrices can be specified independently as $D$ varies. Take rows spanning coordinate hyperplanes with normals the first and second basis vectors, respectively. The resulting minor is nonzero in every characteristic.

Take positions $3,\ldots,d$ of $x$ freely and solve \eqref{eq:rows} for the other two entries. This is a rational inverse on the indicated open chart. Conversely the pair $(A,B)$ recovers the parameters by adding the matrices and reading the specified entries. The chart is nonempty in $\SL_d^2$ since the top rows with independent normals can be completed to matrices of determinant one. Irreducibility proves density.
\end{proof}

\begin{example}[Width two]
For $d=2$ write the top row of $A$ as $(a,b)$ and that of $B$ as $(c,e)$. The two equations for the last row of $A$ have coefficient rows $(-b,a)$ and $(-e,c)$. Their determinant is $ae-bc$. The top rows $(1,0)$ and $(0,1)$ give determinant one even in characteristic two. In this width there are no remaining free entries of the last row. The freedom in the top row and in a third summand below is what permits separation from a predetermined list.
\end{example}

\subsection{Four related targets}

\begin{lemma}\label{lem:tripleSL}
Suppose $M$ is generic in matrix space over a field $K_0$. Over the field generated by its entries, allow any further extension $K_1$ and a finite list of forbidden matrices over $K_1$. With new independent parameters there is a rational decomposition
\[
 A+B=D,\qquad D+C=M,\qquad A,B,C\in\SL_d
\]
in which each of $A,B,C$ has distinct eigenvalues over the algebraic closure. The four matrices $A,B,C,D$ are invertible and pairwise separated, and their differences from every forbidden matrix are invertible.
\end{lemma}
\begin{proof}
Choose a generic $C\in\SL_d$ and put $D=M-C$. Apply the coordinates in Lemma~\ref{lem:sum} to $D$ with new parameters. First work with $M$ variable over $K_0$. Then the procedure parametrizes a dense open subset of $\SL_d^3$. Indeed $D$ is a generic matrix independent of $C$ and the inverse is given by $M=A+B+C$ and the other chart coordinates.

For a generic triple the eigenvalue discriminants are nonzero, by testing diagonal matrices with distinct entries of product one. The three summands have invertible pairwise differences by Lemma~\ref{lem:SLavoid}. The matrix $D$ is generic and independent of $C$, and the two differences $D-A,D-B$ are $B,A$. This verifies all the internal conditions over $K_0$ in the rational function field of $M$ and the parameters. The nonzero rational functions in the parameters remain nonzero under extension of the coefficient field to $K_1$.

For the forbidden matrices we need one further fact. The maps from $\SL_d^3$ to $(M,A)$, to $(M,B)$ and to $(M,C)$ are all dominant onto the product of matrix space and $\SL_d$. Indeed the sum of either two remaining coordinates is dominant by Lemma~\ref{lem:sum}. Thus, over the function field of $M$, each summand taken separately is generic in $\SL_d$. This dominance persists after extension to $K_1$. To see it algebraically, the pullback of coordinate functions gives an injection of the coordinate algebra of $\SL_d$ over the field of $M$ into a localized polynomial ring in the new parameters. Tensoring the injection with $K_1$ preserves injectivity, and the localized polynomial ring still embeds in the rational function field. We may now apply Lemma~\ref{lem:SLavoid} to each forbidden $Z$ and each of $A,B,C$. For $D-Z$ use $D-Z=M-Z-C$ and apply the lemma to $C$ with forbidden matrix $M-Z$. The finite product of these conditions is nonzero.
\end{proof}

\begin{remark}
In the application the four targets are far from independent. They include a matrix, its inverse, a fixed left translate and the inverse of that translate. Applying only dominance of the total addition map, without checking separation on the generic fibre, would leave a gap at precisely this point.
\end{remark}

\subsection{Factoring into split matrices}

We also need each determinant-one summand to be a product of two split diagonalizable determinant-one matrices. The factorization must keep every difference from a given finite list invertible.

\begin{lemma}\label{lem:factorSL}
Let $X\in\SL_d(K)$ have distinct eigenvalues over an algebraic closure. Given a finite list of invertible matrices over $K$, there is a factorization $X=RS$ with
\[
 R,S\in\SL_d(K),\qquad R,S\text{ split with simple spectrum}.
\]
The difference $R-S$ and the differences of $R,S$ from each listed matrix are invertible. The choices can be made rationally with generic parameters before specialization.
\end{lemma}
\begin{proof}
For a variable invertible $P$ take the factorization
\[
 P^{-1}XP=L U,
\]
where $L$ is unit lower triangular and $U$ is upper triangular. The nonzero leading-minor conditions are attainable, as can be seen over an algebraic closure in an eigenbasis. Work on this open set and let $T$ be a variable diagonal matrix with diagonal entries $t_i$ of product one. Set
\[
 R=PLTP^{-1},\qquad S=PT^{-1}UP^{-1}.
\]
Their product is $X$ and both determinants are one. The diagonal entries of $LT$ are pairwise distinct generically, as are those of $T^{-1}U$. Each factor is triangular in the $P$-basis and will therefore split and be diagonalizable after specialization to the field. The difference $R-S$ is generically invertible by testing in an eigenbasis with the $t_i$ free subject to their product.

It remains to avoid each listed $Z$. Put $Z'=P^{-1}ZP$. For $R-Z$ it suffices to consider
\[
 \det(T-L^{-1}Z').
\]
Before imposing the determinant-one constraint, the coefficient of $t_2\cdots t_d$ is $-(L^{-1}Z')_{11}=-Z'_{11}$. The monomial remains distinct on the determinant-one torus. Indeed, all monomials are squarefree and two of their exponent vectors can differ by a nonzero multiple of $(1,\dots,1)$ only for the full and empty products. For $S-Z$ the analogous determinant is
\[
 \det(T^{-1}-Z'U^{-1}).
\]
The coefficient of $t_2^{-1}\cdots t_d^{-1}$ is $-Z'_{11}/U_{11}$, by the first column of the inverse upper triangular matrix. This monomial is also unique on the torus.

The rational function $Z'_{11}$ is nonzero for generic $P$ because an invertible matrix can be triangularized over the algebraic closure with nonzero diagonal. The nonvanishing is compatible with the open condition on the leading minors of $P^{-1}XP$, by irreducibility of $\GL_d$. It follows that neither of the displayed determinants is identically zero on the parameter space. This holds for each forbidden matrix on the same irreducible parameter space. Specialization over $K$ proves the lemma.
\end{proof}

\subsection{The matrix extension}

\begin{theorem}[Weight constraints in matrix size at least two]\label{thm:pin}
Every separated matrix assignment over an infinite field, in size $d\ge2$, extends through \eqref{eq:four}, \eqref{eq:three} and all their power constructions for every $h\ge1$.
\end{theorem}
\begin{proof}
For one mark $r$ take a generic nonsingular $J$ and put $K=rJ$, $J'=J^{-1}$, $K'=K^{-1}$, using the letter $K$ here only for the second target. Each target is separately generic in matrix space. The differences from all earlier matrices are generically invertible. For the pairs $J,K$ and $J',K'$ use invertibility of $r-I$ and the identity
\[
 J^{-1}-K^{-1}=J^{-1}(K-J)K^{-1}.
\]
For all other pairs the two matrices have opposite degrees under $J\mapsto tJ$, and the extreme terms in the determinant are nonzero.

Use Lemma~\ref{lem:tripleSL} successively for all four targets. For each target the earlier choices lie in an extension of the field generated by that target over the original coefficient field. Include all four targets, the old labels and all earlier choices in the forbidden list. The lemma gives the required three summands and intermediate sum. They avoid all listed matrices and each other. Next apply Lemma~\ref{lem:factorSL} to every summand with all choices so far forbidden, including the summand itself. This gives the two factors in \eqref{eq:three}. The matrices chosen as factors satisfy the hypotheses of Lemma~\ref{lem:chain}(3), so every product chain can be attached.

All parameters in the addition and triangular factorization arguments are rational parameters. In particular the resulting factors are triangular in a basis over the parameter field with distinct diagonal entries there. Eigenbases used in Lemma~\ref{lem:chain}(3) consequently exist over that field by linear algebra. Alternatively specialize all data preceding the chains first and then apply the lemma over the original infinite field. Repeating with a fresh generic $J$ for each further mark proves simultaneous extension.
\end{proof}

\section{Adding both input roles}\label{sec:roles}

Call the labels after Section~\ref{sec:pins} the \emph{old labels}. In the version without weight constraints, take the labels at the end of Section~\ref{sec:arithmeticgates} instead. For every old $s\ne\unit$ add two product gates
\begin{equation}\label{eq:roles}
 s a_s=b_s,\qquad c_s s=d_s
\end{equation}
with four private new labels. Do this just once. No further role requirements are made of these new labels. In particular every old nonunit label is both a first and a second factor in some product.

\begin{lemma}\label{lem:roles}
Every separated scalar or matrix assignment over an infinite field extends through \eqref{eq:roles}. The same holds for every monomial assignment over $\prim$.
\end{lemma}
\begin{proof}
For matrices use an independent nonzero scalar multiple of the identity for each new input factor. Its difference from its own output is a scalar multiple of $I-s$ or $s-I$, which is invertible. Its differences and those of its output from all previous choices are generically invertible by varying the scalar. The scalar case is included.

For monomials use a fresh nonzero scalar at each step. If $s$ has degree zero, $s\ne1$ suffices to separate the factor and its output. Otherwise they have different degrees. The product coefficient varies by ordinary multiplication or a Frobenius power of the scalar, each admitting avoidance of finitely many values. This proves the assertion in all cases.
\end{proof}

The resulting gate system is admissible. All products in the chains have distinct fresh inputs or specified nonunit inputs, with outputs syntactically different from them. In particular the two products ending at $Z$ in \eqref{eq:power} are distinct gates, and the inverse gates in \eqref{eq:four} have the unit as \emph{output}. No equality of the two input labels is forbidden by the geometry. The extra relations \eqref{eq:roles} preserve these facts. Lemma~\ref{lem:geom} now applies.

\begin{proposition}[Consequences for representations]\label{prop:interface}
Apply the preceding construction to a system of Section~\ref{sec:systems} with the prescribed field solutions. Use the weight constraints with the common $h$ chosen in Section~\ref{sec:pins}, and add \eqref{eq:roles}. Let $M$ be the resulting matroid.
\begin{enumerate}
\item Its linear characteristic set is $L$. Its algebraic and flock characteristic sets and those of its dual are $S$.
\item Every width-$d$ representation of $M$ recovers a size-$d$ matrix solution of the original system with inner operators. Every size-$d$ solution with identity operators over an infinite field, $d\ge2$, gives a width-$d$ representation.
\end{enumerate}
\end{proposition}
\begin{proof}
The scalar solutions in $L$ lift over the corresponding algebraic closures by Lemmas~\ref{lem:matrixsplit}, \ref{lem:scalarfour}, \ref{lem:chain} and \ref{lem:roles}. Apply Proposition~\ref{prop:transfer}. Conversely a linear representation recovers separated scalars by the same proposition. Lemma~\ref{lem:recover} gives a field solution with identity operators, so the characteristic belongs to $L$.

Every prime in $S$ supplies a finite-field difference solution. It lifts by Lemma~\ref{lem:monosplit}, with the new ordinary weights zero. More precisely, all ordinary labels are degree-zero monomials, so Lemmas~\ref{lem:scalarfour}, \ref{lem:chain} and \ref{lem:roles} apply to this assignment. The monomial implication in Section~\ref{sec:flock} proves both algebraic lower inclusions. On the other hand a flock yields coefficients for which every ordinary weight is zero by Lemma~\ref{lem:zero}. The second assertion of Lemma~\ref{lem:recover} therefore forces the prime to lie in $S$. The positive-characteristic algebraic implication and flock duality give all upper inclusions there. In characteristic zero use the differential criterion and linear duality, the latter recalled in Section~\ref{sec:arithmetic}.

For the matrix assertion use Proposition~\ref{prop:transfer} and Lemma~\ref{lem:recover} for necessity. For sufficiency lift by Lemma~\ref{lem:matrixsplit}, Theorem~\ref{thm:pin} and Lemma~\ref{lem:roles}, then apply Proposition~\ref{prop:transfer} again.
\end{proof}

\section{The group carried by a finite entropy model}\label{sec:group}

In this section we start only with \eqref{eq:entropy} on the completed configuration. The supporting probability space can be arbitrary. No alphabet has a prescribed algebraic structure. We use a multiplicative notation for the recovered group until commutativity has been proved.

\subsection{Uniform supports and Latin rules}

\begin{lemma}\label{lem:uniform}
In an entropy representation of the completed gate matroid all one-point laws are uniform on supports of a common cardinality $q>1$ and $\lambda=\log q$. Any two distinct variables are independent. Each collinear triple has a Latin rule, meaning that each variable is a function of the other two, bijective in each of its inputs when the other is fixed.
\end{lemma}
\begin{proof}
Distinct pairs have joint entropy the sum of their individual entropies, and therefore are independent. The joint entropy of a collinear triple equals that of each of its pairs. The missing variable thus has zero conditional entropy and is a function of that pair. These are the elementary equality cases of the entropy identities \cite{CT}. Restrict all alphabets to their supports. Every input pair occurs, so all these functions are defined everywhere on the corresponding product and equality almost surely is equality on the support.

Write $p_i$ for the marginal mass of the $i$th letter in a supported triple. The mass of the triple is each of
\[
 p_1p_2,\qquad p_1p_3,\qquad p_2p_3,
\]
by the recovered functional relations and pairwise independence. All three marginal masses agree. Since every pair of letters occurs, this makes each marginal uniform with a common size. Knowing any two letters determines the third, giving the bijectivity assertion.

Every point lies on a listed line of size at least three, and all private lines meet the common line. This gives the uniformity everywhere. The entropy of a uniform variable on $q$ letters is $\log q$, which is positive here.
\end{proof}

For any gate the inputs at $U,V,0$ are jointly independent uniform variables. They form a basis, so the joint entropy of all variables equals theirs and all variables are functions of them. Thus all identities below hold on the full Cartesian product of the three input supports for that gate. A choice of the private input in one gate does not identify it with the private input in any other gate.

\subsection{A group from one product}

Choose any product gate. There is at least one by \eqref{eq:roles}, since \eqref{eq:polygon} produces nonunit labels. Denote the letters of $U,V,0$ by $a,b,w$. Write the letters at $1,3,\unit$ as
\[
 f(a,w),\qquad g(b,w),\qquad h(a,b)
\]
by the lines $012U,034V$ and the common line. The three functions are Latin. At one $w_0$ relabel the outputs at $1,3$ so that $f(a,w_0)=a$ and $g(b,w_0)=b$. The decoder giving $\unit$ from $1,3$ is now exactly $h$, since it agrees with $h$ on all pairs by taking $w=w_0$. Hence
\begin{equation}\label{eq:h}
 h(f(a,w),g(b,w))=h(a,b)
\end{equation}
for every $a,b,w$.

Let $\Gamma$ be the group of all pairs $(\alpha,\beta)$ of permutations of the two input alphabets satisfying $h(\alpha(a),\beta(b))=h(a,b)$ for every input. Its action on either alphabet is free. Indeed if $\alpha$ fixes a letter, the resulting identity in $b$ forces $\beta$ to be the identity by the Latin property. Then $\alpha$ is the identity as well. Interchange the inputs for the other action. Thus $|\Gamma|\le q$. By \eqref{eq:h} there are at least $q$ elements, as $w$ yields $q$ distinct pairs by Latinness. Both actions are regular.

Choose an origin in each input alphabet. Label a letter by the inverse of the element taking its origin to it. A simultaneous action by an element now multiplies both labels on the right by its inverse. Every fibre of $h$ has size $q$, since the Latin property gives exactly one second input for each first input and specified output. The fibres therefore are precisely the simultaneous right orbits. By relabelling the output of $\unit$ we obtain
\begin{equation}\label{eq:basegroup}
 h(a,b)=ab^{-1},\qquad a,b\in\Gamma .
\end{equation}
These input and unit labels are fixed for the remainder of the proof. For each other product gate normalize its own outputs at $1,3$ as above. The group of simultaneous symmetries is the same group determined by $h$. Relabel its private input $w$ so that the outputs at $1,3$ become $aw,bw$.

\subsection{The two input roles}

For a label $s$ write $H_s(a,b)$ for its letter as a function of the common inputs. Write $H\sim H'$ if the two outputs differ by a bijection of their alphabets. This is equivalent to equality of the two partitions of the input pairs into fibres, since we have restricted all alphabets to their supports.

\begin{lemma}\label{lem:phipsi}
In a product gate $xy=z$ there are permutations $\phi,\psi$ of $\Gamma$ fixing $1$, possibly depending on the gate, such that
\begin{align*}
 H_x(a,b)&\sim\phi(a)b^{-1},\\
 H_y(a,b)&\sim a\psi(b)^{-1},\\
 H_z(a,b)&\sim\phi(a)\psi(b)^{-1}.
\end{align*}
\end{lemma}
\begin{proof}
Write the output at $2$ as $F(a,w)$ and relabel it so that $F(1,w)=w$. The inputs
\[
 (a,b,w),\qquad (1,bwF(a,w)^{-1},F(a,w))
\]
agree at $2,3$. The line of direction $x$ gives
\[
 H_x(a,b)=H_x(1,bwF(a,w)^{-1}).
\]
For fixed $a,b$ the right input of $H_x(1,-)$ must be independent of $w$. Thus $wF(a,w)^{-1}$ is independent of $w$. Its inverse is a function $\phi(a)$ and $F(a,w)=\phi(a)w$. The Latin property in $a$ gives a permutation fixing $1$. The right input just found is $b\phi(a)^{-1}$, and taking its inverse gives the first assertion.

For point $4$ similarly write $G(b,w)$ and take $G(1,w)=w$. The inputs $(a,b,w)$ and $(awG(b,w)^{-1},1,G(b,w))$ agree at $1,4$. It follows that $G(b,w)=\psi(b)w$ and
\[
 H_y(a,b)=H_y(a\psi(b)^{-1},1).
\]
Again $\psi$ is a permutation fixing $1$.

At $2,4$ the decoder giving $z$ takes the same value on $(\phi(a)w,\psi(b)w)$ for all $w$. At $w=1$ the two arguments range independently over $\Gamma$. The decoder is therefore constant on simultaneous right orbits. It is Latin, so these orbits of size $q$ are its fibres. The third assertion follows.
\end{proof}

\begin{lemma}\label{lem:isotopy}
Let $f,g,f',g'$ be permutations of a group fixing $1$. If
\[
 f(a)g(b)^{-1}\sim f'(a)g'(b)^{-1},
\]
then some automorphism $\tau$ satisfies $f'=\tau f$, $g'=\tau g$.
\end{lemma}
\begin{proof}
Write $\tau$ for the relabelling bijection. It fixes $1$ by taking both inputs $1$. At $b=1$ we have $\tau(f(a))=f'(a)$. At $a=1$ we have $\tau(g(b)^{-1})=g'(b)^{-1}$. The input expressions $f(a)$ and $g(b)^{-1}$ range independently over the whole group. Thus the original relabelling equality is the identity $\tau(st)=\tau(s)\tau(t)$ for all $s,t$. This proves both claimed formulas.
\end{proof}

Every old nonunit label $s$ has a first-factor occurrence and a second-factor occurrence. Compare $\phi(a)b^{-1}$ from its first role with $a\psi(b)^{-1}$ from its second. Lemma~\ref{lem:isotopy} gives $\id=\tau\phi$ and $\psi=\tau$. Thus both permutations are automorphisms, inverse to one another. For every old label there is a uniquely normalized expression
\begin{equation}\label{eq:Hs}
 H_s(a,b)=aP_s(b)^{-1},\qquad P_s\in\Aut(\Gamma),\quad P_{\unit}=\id.
\end{equation}
Indeed requiring $H_s(a,1)=a$ determines the output relabelling, and then setting $a=1$ determines $P_s$. In each first occurrence of $s$ the associated $\phi$ must be $P_s^{-1}$ by comparison with a fixed second occurrence. The new role labels themselves need no such normalization.

For a product with all labels old, Lemma~\ref{lem:phipsi} now gives
\[
 H_z(a,b)\sim P_x^{-1}(a) P_y(b)^{-1}
       \sim a\,P_x(P_y(b))^{-1}.
\]
The second relabelling applies the automorphism $P_x$. Uniqueness in \eqref{eq:Hs} proves
\begin{equation}\label{eq:prodP}
 P_z=P_x\circ P_y.
\end{equation}
In particular the order in the original noncommutative equations has been preserved.

\subsection{Addition forces commutativity}

\begin{lemma}\label{lem:abelian}
For every old addition $x+y=z$ the three automorphisms in \eqref{eq:Hs} satisfy $P_z(b)=P_x(b)P_y(b)$. The group $\Gamma$ is abelian.
\end{lemma}
\begin{proof}
Use letters $a,b,w$ at $U,V,0$ in this addition. The directions $x,V$ on $01,03$ make the outputs at $1,3$ respectively
\[
 f(aP_x(b)^{-1},w),\qquad \ell(b,w).
\]
Relabel these outputs so that $\ell(1,w)=f(1,w)=w$. Direction $U$ on $13$ expresses point $1$ as a function of $a$ and point $3$. At $b=1$ this function is $f$. Thus
\begin{equation}\label{eq:action}
 f(aP_x(b)^{-1},w)=f(a,\ell(b,w)).
\end{equation}
At $a=1$ this gives $\ell(b,w)=f(P_x(b)^{-1},w)$. Since $P_x$ is onto, \eqref{eq:action} gives
\[
 f(at,w)=f(a,f(t,w))\quad\text{for every }a,t,w .
\]
Together with $f(1,w)=w$ this is a left action of $\Gamma$ on the private alphabet. It is regular since $f$ is Latin. Choose an origin in that alphabet and identify it and the two normalized output alphabets with $\Gamma$ using this left action. The outputs at $1,3$ are now
\[
 aP_x(b)^{-1}w,\qquad P_x(b)^{-1}w .
\]

Point $2$ has output $g(aP_z(b)^{-1},w)$ by $02$. At $b=1$ direction $V$ on $12$ gives it as a fixed relabelling of $aw$. Relabel the output so $g(a,w)=aw$ for all $a,w$. Finally the direction $y$ on $23$ expresses point $2$ in terms of $H_y$ and point $3$. At $b=1$ these two inputs are $a,w$ and the output is $aw$, so the decoder is multiplication. It follows that
\[
 aP_z(b)^{-1}w=aP_y(b)^{-1}P_x(b)^{-1}w.
\]
Cancellation and inversion give $P_z(b)=P_x(b)P_y(b)$.

Applying the formula to $bb'$ and using that all three maps are homomorphisms gives
\[
 P_x(b)P_x(b')P_y(b)P_y(b')
   =P_x(b)P_y(b)P_x(b')P_y(b').
\]
Cancelling the outer factors shows $P_x(b')$ commutes with $P_y(b)$ for all $b,b'$. Both are surjective. At least one addition exists, so $\Gamma$ is abelian.
\end{proof}

\begin{theorem}[Recovery from entropy]\label{thm:recovery}
An arbitrary finite entropy representation on a completed configuration yields an abelian group $\Gamma$ of order $q=\exp(\lambda)$ together with an assignment of the old labels by automorphisms in $\End(\Gamma)$. The assignment is separated and satisfies every old gate. It yields a solution of the original ordered equations with all unary operators inner.
\end{theorem}
\begin{proof}
Write the group law additively. The gate equations follow from \eqref{eq:prodP} and Lemma~\ref{lem:abelian}. For two distinct old labels $s,t$ the pair $(H_s,H_t)$ is independent and uniform. Since $(a,b)$ is uniform on $\Gamma^2$, the map
\[
 (a,b)\longmapsto(a-P_s(b),a-P_t(b))
\]
is a bijection of $\Gamma^2$. In particular $P_s-P_t$ has zero kernel. It is an automorphism of the finite group. This proves separation, including from the unit. Apply Lemma~\ref{lem:recover} in the endomorphism ring. The order assertion follows from Lemma~\ref{lem:uniform} and regularity.
\end{proof}

\section{Primary multiplicities and entropy}\label{sec:layers}

The recovered endomorphism ring need not be a matrix ring over a field. We record a restriction on its individual cyclic summands, stronger than the restriction on the total order of the group.

\begin{theorem}[Individual primary multiplicities]\label{thm:multiplicity}
For a matroid in Theorem~\ref{thm:main} or \ref{thm:support} constructed above, let $\Gamma$ be the group in Theorem~\ref{thm:recovery}. Write
\[
 \Gamma_p\simeq\bigoplus_{j\ge1}
     (\ZZ/p^j\ZZ)^{n_{p,j}}
\]
for its $p$-primary part. Each positive $n_{p,j}$ has $p\in P$ and is divisible by $g(p)$. For every infinite field $K$ of characteristic $p$, we have
\begin{equation}\label{eq:layerwidth}
 n_{p,j}>0\quad\Longrightarrow\quad
 n_{p,j}\in\W_K(M).
\end{equation}
For Theorem~\ref{thm:support} we have $n_{p,j}=0$ for $j>1$.
\end{theorem}
\begin{proof}
Put $D=\Gamma_p$, and write $D[p^j]$ for the kernel of multiplication by $p^j$, with $D[1]=0$. Consider
\begin{equation}\label{eq:layer}
 V_{p,j}=\frac{D[p^j]}{D[p^{j-1}]+pD[p^{j+1}]} .
\end{equation}
Every endomorphism preserves all the subgroups in this formula. The denominator is contained in the numerator, and multiplication by $p$ maps the numerator into the denominator. The quotient is naturally an $\FF_p$-vector space.

On a cyclic summand of order $p^r$ with $r<j$, the first denominator term is already the entire summand. If $r>j$ then $pD[p^{j+1}]$ fills the numerator on that summand. For $r=j$ both denominator terms give the subgroup of multiples of $p$. Thus $\dim_{\FF_p}V_{p,j}=n_{p,j}$. The structure theorem for finite abelian groups gives the asserted decomposition \cite{DF}. No choice of a decomposition is needed to define \eqref{eq:layer}.

The induced map
\[
 \End(\Gamma)\longrightarrow\End_{\FF_p}(V_{p,j})
\]
is a unital ring homomorphism. In particular automorphisms and their inverse identities descend, as do all sums and products. For a positive multiplicity we obtain a matrix solution with inner operators, so Proposition~\ref{prop:R}(b) forces $p\in P$ and $g(p)\mid n_{p,j}$. In the finite-spectrum case, Proposition~\ref{prop:R}(d) applied to the original group gives the last assertion.

For \eqref{eq:layerwidth} use more than the solution of the ordered equations. Each old label and each difference descends to an invertible matrix on the layer, by Theorem~\ref{thm:recovery}. Thus the entire old configuration has a separated assignment on the layer, including any power chains. Extend scalars to $K$, attach the new role labels by Lemma~\ref{lem:roles}, and apply Proposition~\ref{prop:transfer}. This also works for multiplicity one.
\end{proof}

\begin{corollary}\label{cor:valuation}
Every entropy alphabet size $q$ of the constructed matroid has all prime factors in $P$ and satisfies \eqref{eq:val} there. If $p\mid q$, the width $v_p(q)$ occurs over every infinite field of characteristic $p$.
\end{corollary}
\begin{proof}
We have $v_p(q)=\sum_{j\ge1}j n_{p,j}$. Apply the theorem and direct sums of subspace representations.
\end{proof}

\begin{corollary}[Size of the primary layers]\label{cor:layerbound}
Let $l$ be the number of old labels, including the unit. In every nonzero layer we have $p^{n_{p,j}}\ge l+1$. In particular a single prescribed matroid can impose this lower bound on the individual multiplicities independently of the size of the other primary parts.
\end{corollary}
\begin{proof}
Fix a nonzero vector $v$ of $V_{p,j}$. The old automorphisms send it to $l$ different nonzero vectors, since their differences are invertible on this quotient. Count the available nonzero vectors.
\end{proof}

\begin{example}
Suppose $g(p)=p$. A group of order $p^p$ is permitted by the valuation test. A cyclic group of that order cannot be the recovered group, since $n_{p,p}=1$. More generally the theorem rules out a single cyclic summand of any particular order whenever the period exceeds one and that summand occurs without another of the same order. Even when the period is one, a multiplicity of one would imply a scalar representation over $\prim$, hence $p\in L$.
\end{example}

\begin{remark}
Only operations on the common-line outputs and their realizations in each individual gate were recovered. The proof does not identify the global law of all private points with a linear realization. It gives exact matrix consequences without imposing a joint coordinate system across the private inputs.
\end{remark}

\section{Descent and additive periods}\label{sec:arithmetic}

\subsection{Duality and base change}

\begin{lemma}\label{lem:duality}
If $M$ has neither loops nor coloops, $\W_K(M)=\W_K(M^*)$ over every field $K$.
\end{lemma}
\begin{proof}
For a width-$d$ representation take ordered bases of its point spaces as columns in blocks of a full-row-rank matrix $A$ with $d r_M(E)$ rows. Let $B$ have as rows a basis of the kernel of $A$, expressed as row vectors. The rank of the columns of $B$ over a subset $I$ is the dimension of the projection of this kernel to the corresponding blocks. The kernel of that projection consists of the relations supported on $E\setminus I$. Thus the rank is
\begin{align*}
 d(|E|-r_M(E))-d\bigl(|E\setminus I|-r_M(E\setminus I)\bigr)
 &=d\bigl(|I|-r_M(E)+r_M(E\setminus I)\bigr)\\
 &=d r_{M^*}(I).
\end{align*}
For a singleton the rank is $d$ by absence of coloops, so the blocks give the desired subspaces. Apply the same argument to the dual.
\end{proof}

Extension of scalars preserves all ranks in \eqref{eq:width} by the minor criterion. Restricting scalars along a finite extension of degree $a$ multiplies all dimensions by $a$ and leaves the sums of the original subspaces unchanged as additive groups. The width therefore becomes $ad$. These facts address different problems. A representation over $\prim$ may be defined over a finite extension of $\FF_p$, but that alone only gives a multiple of the original width over $\FF_p$.

\subsection{Two elementary descent principles}

\begin{lemma}\label{lem:coin}
A nonempty additive subset $W$ of $\pos$ has period $\gcd W$. Its least positive eventual period equals this same number.
\end{lemma}
\begin{proof}
Some finite subset has the indicated gcd. To see this, start with one element. As long as the current gcd fails to divide some element, add such an element and strictly reduce the gcd. Divide the selected generators by their gcd and let $a$ be the first resulting integer. The nonnegative sums of the resulting integers give a submonoid of $\ZZ/a\ZZ$. This is a subgroup since every element has finite order, and it is the entire group by B\'ezout's identity. In each residue choose a nonnegative sum representing it. Adding copies of $a$ supplies every integer beyond the largest chosen sum. Multiply back by the gcd and use additivity. Finally, any eventual period must take a large multiple of the gcd to another multiple of the gcd. Thus it is divisible by that gcd.
\end{proof}

\begin{lemma}\label{lem:finite}
Fix $M$ and $d\ge1$. If $\W_K(M)$ contains $d$ for every infinite field of characteristic $p$, then it contains $d$ for every sufficiently large finite field of characteristic $p$. If the hypothesis holds in all characteristics, there is a common finite-field threshold.
\end{lemma}
\begin{proof}
The assertion that a fixed width is possible is a single first-order sentence in the language of fields. Quantify a matrix with $d r_M(E)$ rows and $d|E|$ columns in blocks of size $d$. For each subset express the required rank by vanishing of all larger minors and nonvanishing of at least one minor of the required size. Rank zero has the usual empty-minor convention.

If there were counterexamples with cardinalities tending to infinity, their ultraproduct over a nonprincipal ultrafilter on the positive integers would be a field failing the same sentence by \L o\'s's theorem \cite{Hodges}. It would be infinite since it satisfies the assertion of having at least $t$ distinct elements for every fixed $t$. In the fixed characteristic case it still has characteristic $p$. In the unrestricted case the hypothesis covers its characteristic whatever it is. Both cases contradict the hypothesis.
\end{proof}

\begin{proposition}\label{prop:descent}
Suppose that for some prime $p$ and positive $g$ every infinite field of characteristic $p$ admits representations of a fixed matroid $M$ in two widths $rg,(r+1)g$ for a fixed $r\ge1$. Then over every field of that characteristic every sufficiently large multiple of $g$ occurs, with a common threshold.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:finite}, both widths occur over the two fields of sizes $p^a,p^{a+1}$ for $a$ sufficiently large. Restricting scalars gives four widths over $\FF_p$,
\[
 arg,\quad a(r+1)g,\quad (a+1)rg,\quad (a+1)(r+1)g.
\]
Their gcd is $g$ by taking the gcd in each pair first. Lemma~\ref{lem:coin} applied to the additive semigroup they generate proves the assertion for $\FF_p$. All fields of that characteristic contain a copy of $\FF_p$.
\end{proof}

The use of consecutive extension degrees is essential to this proof. Restricting every representation from one fixed finite extension could introduce an unwanted factor into the computed period.

\subsection{Entropy constructions over finite fields}

\begin{lemma}\label{lem:linearentropy}
If $d\in\W_{\FF_p}(M)$ then $p^d$ is an entropy alphabet size. If $q_1,q_2$ are entropy alphabet sizes then so is $q_1q_2$.
\end{lemma}
\begin{proof}
Take a vector space $V$ containing the point spaces and a uniformly random linear functional on $V$. For each point record its values on a fixed basis of the corresponding space. For $I\subseteq E$ the joint output is the image of the random functional under a linear map of rank $d r_M(I)$, by the dimension of the span of the basis vectors. All fibres over the image have the same size. Hence the joint entropy equals $d r_M(I)\log p$. For the second assertion use independent realizations of the two models and pair their outputs at each point. Joint entropies on corresponding subfamilies add.
\end{proof}

\section{Proofs of the prescriptions}\label{sec:assembly}

\subsection{The varying periods}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the field characterization in Section~\ref{sec:flock} to choose $\mathcal S$ for $S$. Form $\mathcal R$ as in Proposition~\ref{prop:R}, then the completed configuration of Proposition~\ref{prop:interface}. Its number of gates is finite, since there are finitely many $(a,j)$, the programs are finite, all ordinary labels are marked before adding the auxiliary constructions, and the product chain length is one finite choice. It is simple, $3$-connected and of rank three by Lemma~\ref{lem:geom}. Proposition~\ref{prop:interface} and Lemma~\ref{lem:duality} give part (i).

In any characteristic and width the recovered matrices have the same size as the width. By Proposition~\ref{prop:R}(b) there are no widths in characteristic zero, and in characteristic $p$ all widths are divisible by $g(p)$. For each $p$ take two consecutive sufficiently large multiples of $g(p)$, both at least two. By Proposition~\ref{prop:R}(c) and Proposition~\ref{prop:interface} they occur over all infinite fields of characteristic $p$. Proposition~\ref{prop:descent} gives the required tail over all fields of this characteristic. Duality proves part (ii).

For part (iii), Lemma~\ref{lem:uniform} and Corollary~\ref{cor:valuation} give the form of the scale and divisibility. For each prime choose $c_p$ large enough that every multiple of $g(p)$ at least $c_p$ is a width over $\FF_p$. For $q$ satisfying the stated conditions, Lemma~\ref{lem:linearentropy} realizes each nontrivial factor $p^{v_p(q)}$ and hence $q$. Finally,
\[
 g(p)\mid t v_p(b)
 \quad\Longleftrightarrow\quad
 \frac{g(p)}{\gcd(g(p),v_p(b))}\mid t.
\]
There are only finitely many $p\mid b$. For all sufficiently large $t$ the positive valuations $tv_p(b)$ exceed their individual thresholds. This proves \eqref{eq:lcm} and also excludes every nonmultiple, including small ones.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:support}]
Use instead the field alternatives for finite $S$ in Section~\ref{sec:systems}. No description theorem for $S$ is needed here. All gate lifts and converses in Proposition~\ref{prop:interface} apply with these alternatives. The matrix converse excludes every prime outside $P$ and every impermissible width within $P$. At each $p\in P$ use the same two-width descent as in Theorem~\ref{thm:main}. Theorem~\ref{thm:multiplicity} gives the claimed support and elementary abelian conclusions for finite entropy representations. The construction of admissible large alphabets again uses Lemma~\ref{lem:linearentropy}. These arguments include $P=\varnothing$, in which case there are no positive widths and no positive entropy scales.
\end{proof}

\subsection{The period theorem without flock inputs}

\begin{corollary}\label{cor:standalone}
Let $P$ be \ce\ and let $g$ on $P$ satisfy \eqref{eq:prescription} there. There is a finite simple $3$-connected rank-three matroid with empty linear spectrum, the width and entropy conclusions of Theorem~\ref{thm:support}, and the elementary abelian conclusion for recovered groups. These assertions admit a construction without using any results on flocks or algebraic representability.
\end{corollary}
\begin{proof}
Use only the matrix alternatives of Section~\ref{sec:systems}. Each has the commutator equation \eqref{eq:commutator}, which forbids a field solution. The proof of Proposition~\ref{prop:R}(b)--(d) for these alternatives uses only Proposition~\ref{prop:machine} and Lemma~\ref{lem:multiple}. Use the incidence construction of Section~\ref{sec:gates} and the ordered equations of Section~\ref{sec:arithmeticgates}. Omit the weight constraints entirely, then attach \eqref{eq:roles} to the arithmetic labels. Lemmas~\ref{lem:recover}, \ref{lem:matrixsplit}, \ref{lem:roles} and Proposition~\ref{prop:transfer} give the required width transfer. The group recovery and descent arguments apply unchanged. In particular no coefficient extraction or monomial lower inclusion enters this proof.
\end{proof}

The corollary separates the computability assertion from geometric control. The weight constraints in Sections~\ref{sec:pins} and \ref{sec:SL} permit one to impose the additional characteristic sets without changing the eventual dimension arithmetic.

\subsection{All higher widths}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Use \eqref{eq:all} and Lemma~\ref{lem:allR} in Proposition~\ref{prop:interface}. This gives the characteristic sets and every width at least two over infinite fields, including those of characteristic zero. Apply Lemma~\ref{lem:finite} for just the widths $2$ and $3$, in its unrestricted form. Above a common finite-field size $Q$ these two widths occur, hence all integers at least two occur by direct sum.

Choose $a$ so that $2^a\ge Q$. For any finite field $\FF_q$ the extensions of degrees $a,a+1$ supply both widths $2,3$. Restriction of scalars gives the four integers
\[
 2a,\quad3a,\quad2(a+1),\quad3(a+1).
\]
Their gcd is one and the list is independent of the field. The semigroup argument of Lemma~\ref{lem:coin} therefore gives one final width threshold for all fields. Apply Lemma~\ref{lem:duality} for the dual.
\end{proof}

Over an algebraically closed field the width sets in this theorem are exactly $\pos$ in characteristics in $L$ and $\pos\setminus\{1\}$ in all other characteristics. Indeed the scalar lifts for $p\in L$ use only elements algebraic over $\FF_p$ and hence are available in every algebraically closed field there. In particular the all-width construction and the period construction with $g=1$ differ even when their positive-characteristic periods agree. Their characteristic-zero behaviour distinguishes them.

\begin{corollary}
The matroids in Theorem~\ref{thm:all} admit entropy representations at scale $d\log b$ for every integer $b>1$ and all $d$ beyond one common threshold, for both $M$ and $M^*$.
\end{corollary}
\begin{proof}
Take the uniform width threshold in that theorem and apply Lemma~\ref{lem:linearentropy} over the prime fields dividing $b$. For a prime divisor $p$ take $v_p(b)$ independent copies of the width-$d$ model. Pairing all outputs gives the desired scale.
\end{proof}

\subsection{What duality gives for entropy}

For the period constructions the large-alphabet sufficiency proof gives entropy models for $M^*$ as well. In fact for each $b>1$,
\[
 \E_b(M)\cap\E_b(M^*)
\]
has period \eqref{eq:lcm} whenever the prime factors of $b$ lie in $P$, and is empty otherwise. The exclusion comes from $M$, and the tail from the linear constructions on both. Only the intersection is asserted here. The entropy converse on $M$ uses the private collinear triples and need not apply to a representation on the dual alone.

\section{Sharpness and consequences}\label{sec:consequences}

\subsection{Recovering the divisibility table}

\begin{proposition}\label{prop:sharp}
For a fixed finite loopless matroid, let $P$ consist of the primes with nonempty width set over the prime field and let $g(p)$ be its period there. Then $P$ and $\mathcal D_g$ are \ce. Moreover a scalar representation over any field of characteristic $p$ implies that the common period is one if the periods are the same over all fields of that characteristic.
\end{proposition}
\begin{proof}
Over $\FF_p$, feasibility at a specified width is decidable by enumerating the finitely many matrices in Lemma~\ref{lem:finite}. Dovetail over the primes and widths. As soon as a first successful width is found, output the prime and begin listing multiples of the running gcd of successful widths at this prime. Whenever the gcd decreases, also begin enumerating multiples of the new value. By Lemma~\ref{lem:coin} the gcd eventually equals the period, and every earlier gcd is a multiple of it. Thus the enumeration gives exactly $\mathcal D_g$. A width-one representation on even one of the fields forces period one on that field.
\end{proof}

Consequently within the divisor bound \eqref{eq:prescription} there is no extra computability restriction on this table. When a finite $L$ is prescribed as well, the forced condition on $L$ is exactly the one used in Theorem~\ref{thm:main}. For Theorem~\ref{thm:support} we use $S\subseteq P$ as a sufficient compatibility assumption. We make no general assertion that a flock forces a multilinear representation.

\begin{lemma}\label{lem:decide}
For each of the constructed matroids, feasibility at a given entropy alphabet size $q$ is decidable.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:uniform} the supports may be labelled by $\{1,\ldots,q\}$. Use a fixed basis and the $q^3$ equally likely triples of its values. Every other point is given by a table on these triples. There are finitely many collections of tables. For a subset $I$, take a basis of its restriction. Those basis variables must be independent uniform variables, and all other variables in $I$ are functions of them. Thus the joint law on $I$ is uniform on $q^{r_M(I)}$ distinct outputs. Conversely these exact support and multiplicity conditions give \eqref{eq:entropy} for the given scale. They can be checked by counting table entries, without deciding an equality between real logarithms.
\end{proof}

For these matroids one may therefore also enumerate the period table from the entropy data alone by applying the running gcd procedure to $\E_p(M)$. In particular the period computation does not become easier merely by allowing nonlinear realizations.

\subsection{Nested prime sets and ineffective thresholds}

Let $A_1\supseteq A_2\supseteq\cdots\supseteq A_k$ be any nested \ce\ sets of primes. Define
\[
 h(p)=|\{i:p\in A_i\}|,\qquad g(p)=p^{k-h(p)}.
\]
Start with multiples of $p^k$ at every prime. Each time a new membership of $p$ is observed, lower the current exponent by one and add the multiples of that smaller power. Repetitions of the same enumeration event have no effect. This enumerates exactly $\mathcal D_g$.

\begin{corollary}\label{cor:nested}
One fixed matroid as in Theorem~\ref{thm:main} with $L=\varnothing$ and $m=1$ has, simultaneously for $1\le i\le k$ and every field $K$ of characteristic $p$,
\begin{align*}
 p\in A_i
 &\ \Longleftrightarrow\
 \exists d\in\W_K(M)\quad p^{k-i+1}\nmid d\\
 &\ \Longleftrightarrow\
 \exists t\in\E_p(M)\quad p^{k-i+1}\nmid t .
\end{align*}
One may prescribe any flock spectrum $S$ as in the theorem.
\end{corollary}
\begin{proof}
Membership in $A_i$ is equivalent to $h(p)\ge i$. In this case arbitrarily large multiples of $g(p)$ have valuation $k-h(p)$, by taking the multiplier prime to $p$. They occur in both sets. Otherwise all admissible widths and exponents are divisible by $p^{k-i+1}$.
\end{proof}

\begin{corollary}
If $A_i$ is undecidable there is no total computable function of $p$ bounding, for $p\in A_i$, the first witness to the width test over $\FF_p$ in Corollary~\ref{cor:nested}. There is no such bound for the entropy test either.
\end{corollary}
\begin{proof}
A proposed bound gives a decision procedure by finite search, using Proposition~\ref{prop:sharp} for individual widths over the prime field and Lemma~\ref{lem:decide} for entropy. Existence of any witness is the required membership test.
\end{proof}

For the example $k=1$ a computable upper bound on the onset of the tail, even just on the primes of period one, would give such a witness bound. Indeed one of two successive positive integers at or above the bound is prime to $p$. The common threshold across fields in Theorem~\ref{thm:main} cannot in general be sharpened to a computable threshold as a function of the characteristic.

\subsection{A fixed modulus and a composite alphabet}

The characteristic power is not needed for all undecidability phenomena. Fix any integer $m>1$ and any \ce\ set $A$ of primes. Set
\[
 g(p)=
 \begin{cases}1 & p\in A,\\ m & p\notin A.\end{cases}
\]
This satisfies \eqref{eq:prescription} with $k=1$. The tests for a width or an entropy exponent not divisible by $m$ now both recover $A$. The modulus does not vary with the input prime. Taking $m=2$ gives an odd-dimension question over prime fields with one fixed matroid.

With $m=6$ and $b=2^2 3^3$, suppose $2,3\notin A$. Formula \eqref{eq:lcm} gives period
\[
 \lcm(6/2,6/3)=6.
\]
If $2$ alone among these primes enters $A$ the period is $2$. If $3$ alone enters it the period is $3$. Both memberships together give period one. The valuation formula, rather than a product of the separate periods of $\E_p(M)$, is needed for this dependence on the exponents in $b$.

\begin{corollary}[Degrees of the period functions]
For each computably enumerable Turing degree there is a single matroid, with a width in every positive characteristic, for which the following three functions have exactly that degree.
\begin{enumerate}
\item The period of $\W_{\FF_p}(M)$ as a function of $p$.
\item The period of $\E_p(M)$ as a function of $p$.
\item The period of $\E_b(M)$ as a function of an arbitrary integer $b>1$.
\end{enumerate}
The first two functions take only the values one and two.
\end{corollary}
\begin{proof}
Identify the natural numbers computably with the primes in increasing order and take $A$ of the specified degree. Use the fixed modulus $m=2$. Evaluating any of the three functions on a prime decides membership in $A$. Conversely membership gives the first two functions directly and the third by \eqref{eq:lcm}, since the prime divisors of a given integer can be listed by finite search.
\end{proof}

For the prime-field function the upper bound by a computably enumerable degree also follows whenever the table is enumerable and the period is finite at every prime. Given the table as an oracle, the first positive $t$ with $(p,t)$ in the table is the period. An oracle computing the period decides the table by division. No running-time assertion is involved.

\subsection{A nontrivial choice of flock spectrum}

For an example with infinitely many admitted and excluded flock characteristics, take the field equations
\[
 i^2=-1,\qquad 2u=1,\qquad \sigma(i)=-i .
\]
In odd characteristic congruent to $3$ modulo $4$, Frobenius exchanges the two roots of $X^2+1$ in the quadratic extension. For $p\equiv1\bmod4$ both roots are in the prime field and every field automorphism fixes them. The second equation excludes $2$. The spectrum therefore consists precisely of primes congruent to $3$ modulo $4$. Taking $L=\varnothing$ allows the nested tables just constructed for this same flock spectrum. Taking $L=\{3\}$ instead requires $g(3)=1$ and leaves the tables at all other primes free within \eqref{eq:prescription}.

\subsection{Remaining distinctions}

The period controls an additive tail. The finite exceptional widths over $\FF_p$ need not agree with those over $\prim$. The argument does not prescribe those exceptions, nor does it classify the realizable functions beyond the divisor bound $mp^k$. In the entropy case the recovered cyclic multiplicities give constraints even on individual small alphabets. A converse at every small alphabet would require a realization argument beyond the infinite-field projection and the two-width descent used here.

The proof also leaves open whether an arbitrary infinite flock spectrum can be imposed while restricting the multilinear support to an arbitrary \ce\ superset of it. In the finite-spectrum argument each exceptional field alternative carries a specific prime equation. For the infinite-spectrum theorem the triangular equations instead enforce divisibility in every characteristic. These are different uses of the field alternatives, and the statement about elementary abelian primary parts was proved only in the former setting.

\end{document}